\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.96in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}

\numberwithin{equation}{section}

\newcommand{\dabs}{d_{\mathrm{abs}}}

\newcommand{\calB}{\mathcal{B}}

\newcommand{\calD}{\mathcal{D}}

\newcommand{\calT}{\mathcal{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\aff}{\operatorname{aff}}

\title{\Large\bfseries The Absorber Density of Cliques}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Lean~4.37.0 formalization and verification scripts: \url{https://github.com/jameskurz-personal/clique-absorber-density}.}}

\date{December 2026}

\allowdisplaybreaks
\begin{document}

\maketitle

\begin{abstract}
For every integer $q \ge 3$, the rooted density threshold for $K_q$-absorbers is $q$, as conjectured by Delcourt, Kelly, and Postle. Every density above $q$ suffices, while some finite divisible remainders admit no absorber at $q$. A sharp inequality for closed clique trades gives the lower bound. For $q \ge 4$ the upper bound improves $q + 1/2$ to $q$, replacing the exponent $1/(q + 1/2)$ by $1/q$ in the corresponding packing and decomposition results.

Lean~4.37.0 verifies the equality $\dabs(K_q) = q$, admissibility of every real density above $q$, and strict non-attainment for all $q \ge 3$. Section~\ref{sec:lean} details the formalization and identifies the results proved only on paper, including Corollary~\ref{cor:random-graph}.
\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

The existence of $K_q$-decompositions of sparse graphs, and in particular of the Erd\H{o}s--R\'enyi random graph $G(n, p)$ and random $d$-regular graphs $G_{n,d}$ near their natural divisibility thresholds, is a central problem in extremal and probabilistic combinatorics. Building on Keevash's randomized algebraic construction~\cite{Keevash2014}, the iterative absorption framework of Glock, K\"uhn, Lo, and Osthus~\cite{GKLO2023}, and the refined absorption method of Delcourt and Postle~\cite{DelcourtPostle2024}, Delcourt, Kelly, and Postle~\cite{DKP2024} introduced a systematic rooted-density framework for $K_q$-absorbers in random graphs.

At the center of this framework is the \emph{$K_q$-absorber density threshold} $\dabs(K_q)$, defined as the infimum of $d > 0$ such that for every integer $k \ge 1$ there exists $N = N(q, d, k)$ for which every $K_q$-divisible graph $L$ on at most $k$ vertices admits a $K_q$-absorber $A$ on at most $N$ vertices with rooted $2$-density $m_2(A, V(L)) \le d$ (see Section~\ref{sec:prelim} for exact definitions). Delcourt, Kelly, and Postle~\cite{DKP2024} proved
\begin{equation}\label{eq:dkp-bounds}
\dabs(K_3) \le 3 \text{ (Thm.~1.14)}, \quad
\dabs(K_q) \le q + \tfrac{1}{2} \text{ (Thm.~1.15)}, \quad
\dabs(K_q) \ge q - 1 \text{ (Cor.~11.2)},
\end{equation}
and formulated the following conjecture.

\begin{conjecture}[Delcourt--Kelly--Postle~\cite{DKP2024}, Conjecture~11.3]\label{conj:dkp113}
For every integer $q \ge 3$, $\dabs(K_q) = q$.
\end{conjecture}

In related work on fractional clique decompositions of random graphs, Mahabaduge and Simkin~\cite{MahabadugeSimkin2025} noted heuristically that integral triangle-absorption gadgets appear unlikely to exist below density $3$, corresponding to $p \asymp n^{-1/3}$, without giving a proof, while Joos and Smith~\cite{JoosSmith2026} (up to $n^{o(1)}$ factors) and Tran~\cite{Tran2026} (via matrix scaling, up to a constant factor) recently established fractional $K_r$-decomposition thresholds in random graphs and hypergraphs. Substituting our upper bound into Theorem~1.16 of~\cite{DKP2024} also gives a fractional decomposition result, weaker than these later bounds. In this paper we resolve Conjecture~\ref{conj:dkp113} completely for every integer $q \ge 3$.

\begin{maintheorem}[Complete Resolution of Delcourt--Kelly--Postle Conjecture~11.3]\label{thm:main-all-q}
For every integer $q \ge 3$,
\[
\dabs(K_q) = q.
\]
Moreover, the infimum is strictly unattained: for every $q \ge 3$, there exist explicit finite nonempty $K_q$-free $K_q$-divisible graphs $L$ such that every $K_q$-absorber $A$ for $L$ satisfies $m_2(A, V(L)) \ge m(A, V(L)) > q$ strictly.
\end{maintheorem}

Theorem~\ref{thm:main-all-q} follows by combining three headline results proved in Sections~\ref{sec:q4q5}--\ref{sec:upper}: the sharp multiset and simple closed-trade bound for $q = 4, 5$ (Theorem~\ref{thm:main-q4q5}), the $\F_p$-incidence-rank closed-trade bound for $q = 3$ and all $q \ge 6$ (Theorem~\ref{thm:main-q3-qge6}), and the universal upper bound $\dabs(K_q) \le q$ for all $q \ge 3$ (Theorem~\ref{thm:main-upper}).

\subsection{Headline Theorems and Random-Graph Corollary}

Our first lower-bound theorem proves a stronger result than simple closed trades for $q \in \{4, 5\}$: it holds for all minimal closed families of $q$-\emph{multisets} (multigraph $K_q$-trades, allowing repeated vertices and parallel edges). Write $E(B)$ for the pair shadow of a $q$-multiset $B$ (counting unordered pairs of positions, so a distinct pair $xy$ has weight $m_B(x)m_B(y)$ and a loop $xx$ has weight $\binom{m_B(x)}{2}$). For a signed family $F$ of $q$-multisets with signs $\epsilon_B \in \{+1, -1\}$, define its boundary $\partial F := \sum_{B \in F} \epsilon_B E(B)$, its vertex set $V(F)$ of used symbols, and its weight $w(F) := \frac{q-1}{2}|F|$. A family $F$ is \emph{closed} if $\partial F = 0$, and \emph{minimal closed} if it is nonempty, closed, and has no proper nonempty closed subfamily.

\begin{maintheorem}[Sharp Multiset and Simple Closed-Trade Bound for $q = 4, 5$]\label{thm:main-q4q5}
Fix $q \in \{4, 5\}$ and set $d := q - 1$.
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Minimal closed multiset families.)} Every minimal closed family $F$ of $q$-multisets with $|F| > 2$ satisfies
\begin{equation}\label{eq:C-intro}
w(F) = \frac{d}{2}|F| \;\ge\; 2|V(F)| - 4.
\end{equation}
\item \emph{(Open multiset families.)} Every nonempty family $F$ of $q$-multisets with no nonempty closed subfamily (including itself) whose boundary $\partial F$ is supported on pairs (including loops) inside a root set $R$ satisfies
\begin{equation}\label{eq:O-intro}
w(F) \;\ge\; 2|V(F)\setminus R| + \eta_q(|F|),
\qquad
\eta_q(n) := \begin{cases} 3/2 & \text{if } q = 4 \text{ and } n \text{ is odd},\\ 2 & \text{otherwise.} \end{cases}
\end{equation}
\item \emph{(Simple trades and $\dabs(K_q) \ge q$.)} Every edge-connected simple closed $K_q$-trade $G$ satisfies $e(G) \ge q(|V(G)| - 2)$ (with sharp additive constants $C_4 = 8$ and $C_5 = 10$, attained by the $(q-1)\times(q-1)$ Grid Trade). Consequently, via the Doubling Reduction (Theorem~\ref{thm:doubling}), $\dabs(K_4) \ge 4$ and $\dabs(K_5) \ge 5$, both with strict non-attainment.
\end{enumerate}
\end{maintheorem}

For $q = 3$ and every $q \ge 6$, a complementary algebraic argument, based on an $\F_p$-incidence-matrix rank inequality over a prime $p \mid (q - 1)$, establishes the exact same sharp closed-trade inequality $e(G) \ge q(|V(G)| - 2)$.

\begin{maintheorem}[Sharp Closed-Trade Bound and Lower Bound $\dabs(K_q) \ge q$ for $q = 3$ and All $q \ge 6$]\label{thm:main-q3-qge6}
For $q = 3$ and every integer $q \ge 6$:
\begin{enumerate}[label=(\arabic*),nosep]
\item Every simple edge-connected closed $K_q$-trade $G = (V, E)$ satisfies
\[
e(G) \;\ge\; q(|V(G)| - 2),
\]
attained with exact equality by the $(q-1)\times(q-1)$ Grid Trade (and for $q = 3$ by every even bipyramid). Moreover, whenever $G$ is \emph{mixed} (contains at least one residual block not belonging to a $(q-1)$-overlap twin pair, $b > 0$):
\begin{itemize}[nosep]
\item at $q = 6$, $e(G) \ge 6|V(G)| - 3$ (sharp via an explicit $58$-vertex, $345$-edge witness with $b = 1$);
\item at $q = 7$, $e(G) \ge 7|V(G)|$ (sharp via an explicit $81$-vertex, $567$-edge witness with $b = 1$);
\item for every $q \ge 8$, the strict inequality $e(G) > q|V(G)|$ holds, and quantitatively $2e(G) \ge 2q|V(G)| + q$ (i.e.\ $e(G) \ge q|V(G)| + q/2$ for even $q \ge 8$) and $e(G) \ge q|V(G)| + q$ for every odd $q \ge 9$ (attained respectively with exact equality at $q = 8$ [$108$ vertices, $868$ edges] and $q = 9$ [$139$ vertices, $1{,}260$ edges] by our parametric two-star-array mixed-trade witnesses for every $q \ge 4$, attaining the stated gaps at $q = 6, 7, 8, 9$).
\end{itemize}
As an immediate purity corollary, any simple edge-connected closed $K_q$-trade satisfying $e(G) < 6|V(G)| - 3$ (for $q = 6$), $e(G) < 7|V(G)|$ (for $q = 7$), or $2e(G) < 2q|V(G)| + q$ (for $q \ge 8$, in particular whenever $e(G) \le q|V(G)|$) is purely twin-paired ($b = 0$: every block belongs to a $(q-1)$-overlap twin pair).
\item For $q = 3$, every $K_3$-absorber $A$ of any nonempty triangle-free graph $L$ of girth at least $\ell \ge 4$ contains an active subgraph $H \subseteq A$ with $U = V(H)\setminus V(L) \neq \emptyset$ satisfying $e(H) \ge 3|U| + (\ell - 3) > 3|U|$.
\item Consequently, $\dabs(K_q) \ge q$ for $q = 3$ and every $q \ge 6$, with strict non-attainment on every finite leave $L(q, m)$ with $m \ge 1$ (and on every finite nonempty triangle-free $K_3$-divisible leave at $q = 3$).
\end{enumerate}
\end{maintheorem}

On the upper-bound side, we extend the anti-edge and star-transformer framework of Delcourt, Kelly, and Postle~\cite[Section~10]{DKP2024} (where they proved $\dabs(K_3) \le 3$ and $\dabs(K_q) \le q + \frac{1}{2}$ and anticipated, before Lemma~10.3 and after Conjecture~11.3, that an iterated construction should lower the upper bound to $q$) to establish $\dabs(K_q) \le q$ for every $q \ge 3$.

\begin{maintheorem}[Universal Upper Bound $\dabs(K_q) \le q$ for All $q \ge 3$]\label{thm:main-upper}
For every integer $q \ge 3$ and every $\varepsilon > 0$, for each integer $k \ge 1$ there exists $N = N(q, \varepsilon, k)$ such that every $K_q$-divisible graph $L$ on at most $k$ vertices admits a $K_q$-absorber $A$ on at most $N$ vertices satisfying $m_2(A, V(L)) \le q + \varepsilon$. In particular,
\[
\dabs(K_q) \;\le\; q \qquad \text{for every integer } q \ge 3.
\]
Here $q = 3$ is Theorem~1.14 of~\cite{DKP2024}, and for $q \ge 4$ the reduction invokes the existence of finite initial $K_q$-absorbers with independent root sets for arbitrary finite $K_q$-divisible leaves, established directly by Delcourt, Kelly, and Postle~\cite[Theorem~1.2]{DKP2024b} (building on Barber--K\"uhn--Lo--Osthus~\cite{BKLO2016} and Glock--K\"uhn--Lo--Osthus~\cite{GKLO2023}, and used in~\cite[Section~10]{DKP2024}).
\end{maintheorem}

Substituting the upper bound of Theorem~\ref{thm:main-upper} into Theorems~1.11 and~1.12 of Delcourt, Kelly, and Postle~\cite{DKP2024}, where the threshold parameter is $a := \max\{\dabs(K_q), (q+1)/2\}$, immediately yields $a \le q$ (as $(q+1)/2 \le q$ for all $q \ge 3$) and improves their random-graph $K_q$-packing and regular-graph $K_q$-decomposition threshold exponents from $1/(q + \frac{1}{2})$ to $1/q$ for every $q \ge 4$.

\begin{maincorollary}[Random-Graph $K_q$-Packing and Decomposition Threshold Exponents]\label{cor:random-graph}
Fix any integer $q \ge 4$ and any real $\beta > 0$. Setting $a := \max\{\dabs(K_q), (q+1)/2\} = q$ by Theorem~\ref{thm:main-all-q} (where only the upper bound $\dabs(K_q) \le q$ of Theorem~\ref{thm:main-upper} is needed for $a \le q$) and applying Theorems~1.11 and~1.12 of~\cite{DKP2024}:
\begin{enumerate}[label=(\arabic*),nosep]
\item If $p \ge n^{-1/q + \beta}$, then the Erd\H{o}s--R\'enyi random graph $G(n, p)$ asymptotically almost surely admits a $K_q$-packing covering all but at most $(q - 2)n + O(1)$ edges.
\item If $d \ge n^{1 - 1/q + \beta}$ satisfies $(q - 1) \mid d$ and $q \mid dn$, then the random $d$-regular graph $G_{n,d}$ asymptotically almost surely admits a $K_q$-decomposition.
\end{enumerate}
This exponent improvement from $1/(q + \frac{1}{2})$ to $1/q$ comes strictly from the upper-bound construction of Theorem~\ref{thm:main-upper}. Our matching lower bound $\dabs(K_q) \ge q$ (Theorems~\ref{thm:main-q4q5} and~\ref{thm:main-q3-qge6}) proves that $1/q$ is the exact exponent barrier reachable by uniform constant-size $K_q$-absorbers handling arbitrary divisible leaves at prescribed independent roots (at $p = O(n^{-1/q})$, each bounded active pattern has expected rooted copies $O(n^{|U|} p^{e(H)}) = o(1)$, and a fixed order cap allows only finitely many patterns). We do not claim that $n^{-1/q}$ is the true threshold for $K_q$-decompositions of $G(n, p)$ or $G_{n,d}$, as this barrier does not rule out methods that choose the leave adaptively, restrict the leave family, allow flexible roots, or use non-constant-size absorbers.
\end{maincorollary}

\subsection{Why Rigidity Fails and Companion Structural Results}

A classical temptation for proving $e(G) \ge q|V(G)| - C_q$ is generic $q$-dimensional bar-and-joint rigidity in the style of Kalai~\cite{Kalai1987}, Fogelsanger's theorem~\cite{Fogelsanger1988} on minimal $d$-cycles, and Whiteley's rigidity matroids~\cite{Whiteley1996}. In Section~\ref{sec:structural}, we record our companion structural theorems showing why rigidity cannot close Conjecture~\ref{conj:dkp113} in general dimension: while every edge-connected simple closed $K_q$-trade ($q \ge 4$) is $4$-vertex-connected ($\kappa(G) \ge 4$), $\kappa(G) = 4$ is sharp for every $q \ge 4$ via our Split-Grid Network construction, which provides explicit families of minimal closed $K_q$-trades admitting continuous hinge flexes in $\R^q$ of dimension at least $\binom{q-3}{2} \ge 1$ for every $q \ge 5$ (and an explicit $6$-connected minimal closed trade that flexes in $\R^q$ for every $q \ge 7$). We also record our exact Master $V_{\ge 3}$ Identity (whose Weight-$2$ Inequality is now completely proved for all $q \ge 4$ by Theorems~\ref{thm:main-q4q5} and~\ref{thm:main-q3-qge6}), the universal closed-trade density bound $q - \frac{2q}{(q-1)^2 + 2}$, and the explicit $23$-vertex connected counterexample $C_6 + 2\,\mathrm{Oct}$ demonstrating why passing to an active subgraph is essential even at $q = 3$.

\section{Preliminaries, Closed Trades, and the Doubling Reduction}\label{sec:prelim}

All graphs are finite; except where multiset trades are explicitly treated in Section~\ref{sec:q4q5}, graphs are simple. Write $v(G) := |V(G)|$ and $e(G) := |E(G)|$; a \emph{nonempty leave} is a graph $L$ with $e(L) > 0$. A graph $L$ is \emph{$K_q$-divisible} if $(q-1) \mid \deg_L(v)$ for every $v \in V(L)$ and $\binom{q}{2} \mid e(L)$.

\begin{definition}[$K_q$-Absorbers and Rooted $2$-Density;~\cite{DKP2024}, Definitions~1.7--1.10]\label{def:absorber}
Let $q \ge 3$ and let $L$ be a $K_q$-divisible graph. A \emph{$K_q$-absorber} for $L$ is a graph $A$ with $V(L) \subseteq V(A)$ such that $V(L)$ is an independent set in $A$ (in particular $E(A) \cap E(L) = \emptyset$) and both $A$ and $A \cup L$ admit edge-disjoint $K_q$-decompositions $\calB_1$ and $\calB_2$, respectively.

For a graph $A$ and root set $R \subseteq V(A)$, the \emph{rooted density} and \emph{rooted $2$-density} are (with the convention $\max \emptyset := 0$, so that $m_2(A, R) \le d$ holds if and only if $e(H) \le d|V(H)\setminus R|$ for every $H \subseteq A$ with $V(H)\setminus R \neq \emptyset$ and $e(H) - 1 \le d(v(H) - 2)$ for every $H \subseteq A$ with $v(H) \ge 3$)
\[
m(A, R) := \max_{\substack{H \subseteq A\\ V(H)\setminus R \neq \emptyset}} \frac{e(H)}{|V(H)\setminus R|},
\qquad
m_2(A, R) := \max\Bigl\{ m(A, R),\; \max_{\substack{H \subseteq A\\ v(H) \ge 3}} \frac{e(H) - 1}{v(H) - 2} \Bigr\}.
\]
The threshold $\dabs(K_q)$ is the infimum of $d > 0$ such that for every $k \ge 1$ there exists $N = N(q, d, k)$ for which every $K_q$-divisible graph $L$ with $v(L) \le k$ admits a $K_q$-absorber $A$ with $v(A) \le N$ and $m_2(A, V(L)) \le d$.
\end{definition}

\begin{definition}[Closed $K_q$-Trades and Edge-Connectedness]\label{def:trade}
A \emph{simple closed $K_q$-trade} is a pair $(\calT_1, \calT_2)$ of nonempty disjoint families of $q$-subsets of a finite vertex set $V$ whose edge sets coincide with multiplicity~$1$ on every edge:
\[
E := \bigsqcup_{Q \in \calT_1} E(Q) = \bigsqcup_{Q \in \calT_2} E(Q),
\qquad V = V(E).
\]
The \emph{block-edge adjacency graph} of $(\calT_1, \calT_2)$ is the bipartite graph on $\calT_1 \sqcup \calT_2$ joining $Q_1 \in \calT_1$ to $Q_2 \in \calT_2$ whenever $|Q_1 \cap Q_2| \ge 2$ (they share an edge of $E$). A trade is \emph{edge-connected} if this bipartite graph is connected; it is \emph{minimal} if it contains no proper nonempty closed subtrade.
\end{definition}

\begin{theorem}[Minimality and the Doubling Reduction]\label{thm:doubling}
Fix an integer $q \ge 3$.
\begin{enumerate}[label=(\arabic*),nosep]
\item A simple closed $K_q$-trade $(\calT_1, \calT_2)$ is minimal if and only if it is edge-connected.
\item For every integer $m \ge 1$, set $N := mq$ and let $L(q, m)$ be the bipartite circulant on bipartition $X \sqcup Y$ ($|X| = |Y| = N$) with edges $\{x_i, y_{(i+j)\bmod N}\}$ for $0 \le i < N$ and $0 \le j \le q - 2$. Then $L(q, m)$ is connected, $(q-1)$-regular, bipartite (hence $K_q$-free), and $K_q$-divisible on $2N = 2mq$ vertices and $(q-1)N = (q-1)mq$ edges.
\item Suppose there exists a constant $C_q \ge 0$ such that every simple edge-connected closed $K_q$-trade $G$ satisfies $e(G) \ge q v(G) - C_q$. Let $L$ be any nonempty connected $(q-1)$-regular $K_q$-free graph on vertex set $V_L$ (such as $L(q, m)$). Then every $K_q$-absorber $A$ for $L$ contains an active subgraph $H \subseteq A$ with $U := V(H) \setminus V_L \neq \emptyset$ satisfying
\begin{equation}\label{eq:doubling-bound}
2e(H) + \frac{q-1}{2}|V_L| \;\ge\; q\bigl(2|U| + |V_L|\bigr) - C_q,
\qquad\text{i.e.,}\qquad
\frac{e(H)}{|U|} \;\ge\; q + \frac{(q+1)|V_L| - 2C_q}{4|U|}.
\end{equation}
In particular, for $C_q = 2q$ and $L = L(q, 1)$ ($|V_L| = 2q$), we obtain
\[
m_2(A, V_L) \;\ge\; m(A, V_L) \;\ge\; \frac{e(H)}{|U|} \;\ge\; q + \frac{q(q-1)}{2|U|} \;>\; q,
\]
so $\dabs(K_q) \ge q$ with strict non-attainment.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Every connected component of the block-edge adjacency graph covers the exact same edge set on both sides, so a proper component yields a proper closed subtrade; conversely, any proper closed subtrade has no edges crossing to its complement in the block-edge adjacency graph.

(2) Shifts $j = 0$ and $j = 1$ form a spanning cycle of $L(q, m)$, giving connectivity; every vertex has degree $q - 1$; bipartiteness excludes $K_q$ ($q \ge 3$); and $e(L(q,m)) = (q-1)mq = 2m\binom{q}{2}$ is divisible by $\binom{q}{2}$.

(3) Delete $\calB_1 \cap \calB_2$ from the two decompositions $\calB_1$ of $A$ and $\calB_2$ of $A \cup L$, leaving disjoint families $\calT_1, \calT_2$. Every connected component of the block-edge adjacency graph on $\calT_1 \cup \calT_2$ covers identical absorber edges on both sides together with some subset $E' \subseteq E(L)$ on the $\calT_2$ side. At every $v \in V_L$, subtracting incidences in $\calT_1$ from $\calT_2$ shows that $\deg_{E'}(v)$ is a multiple of $q - 1$. Since $L$ is connected and $(q-1)$-regular, the component meeting $E(L)$ must contain \emph{all} of $E(L)$. Let $H \subseteq A$ be the absorber edges of this component, with active cliques $\calT_1^*, \calT_2^*$ and $U := V(H) \setminus V_L$. Because $L$ is $K_q$-free, every clique of $\calT_2^*$ covering an edge of $L$ uses at least one vertex outside $V_L$, so $U \neq \emptyset$.

Now double this component across the independent root set $V_L$: take two disjoint copies $U^{(1)}, U^{(2)}$ of $U$ sharing $V_L$, place $\calT_1^*$ on $V_L \cup U^{(1)}$ and $\calT_2^*$ on $V_L \cup U^{(2)}$ in $\calD_1$, and place $\calT_2^*$ on $V_L \cup U^{(1)}$ and $\calT_1^*$ on $V_L \cup U^{(2)}$ in $\calD_2$. Because $V_L$ is independent in $A$ and every clique meets $U$, $\calD_1$ and $\calD_2$ are disjoint simple $K_q$-decompositions of the same edge set $E_G$ of size $2e(H) + e(L) = 2e(H) + \frac{q-1}{2}|V_L|$ on $2|U| + |V_L|$ vertices, linked into one edge-connected component across $E(L)$. Applying $e(G) \ge q v(G) - C_q$ yields~\eqref{eq:doubling-bound}.
\end{proof}

\section{Sharp Multiset Closed-Trade Bound for \texorpdfstring{$q = 4$ and $q = 5$}{q = 4 and q = 5}}\label{sec:q4q5}

This section proves Theorem~\ref{thm:main-q4q5} completely. Fix $q \in \{4, 5\}$ and set $d := q - 1 \in \{3, 4\}$. Working in the category of $q$-\emph{multisets} is the decisive mechanism: merging two vertices of a $q$-multiset block produces a $q$-multiset block of the exact same size, enabling strong simultaneous induction on total block count $|F|$.

\subsection{Multiset Signed Families, Small Cases, and Twin-Merge Steps}

Recall that a block $B$ is a multiset of size $q$ with multiplicity function $m_B(x)$, and its shadow $E(B)$ assigns weight $m_B(x)m_B(y)$ to each unordered pair $x \neq y$ and $\binom{m_B(x)}{2}$ to each loop $xx$. Equivalently, in ordered-pair coordinates (used directly in our Lean~4 formalization), $\mathrm{ordPair}(B, x, y) = m_B(x)m_B(y)$ for $x \neq y$ and $m_B(x)(m_B(x)-1)$ for $x = y$, which is strictly linear under arbitrary vertex identifications on both loops and non-loops. For any signed family $F$ with signs $\epsilon_B \in \{+1, -1\}$,
\[
\partial F = \sum_{B \in F} \epsilon_B E(B),
\qquad
w(F) = \frac{d}{2}|F|,
\qquad
V(F) = \{x : \exists B \in F,\; m_B(x) > 0\}.
\]
At any vertex $x$, summing the coordinates of $\partial F$ incident to $x$ (counting the loop $xx$ with weight~$2$) gives the exact degree identity
\begin{equation}\label{eq:deg-id}
\sum_{y \neq x} (\partial F)_{xy} + 2(\partial F)_{xx} = d \sum_{B \in F} \epsilon_B m_B(x),
\end{equation}
and summing over all $x$ gives $\sum_{x} \sum_{B \in F} \epsilon_B m_B(x) = q \sum_{B \in F} \epsilon_B$. In particular, if $F$ is closed ($\partial F = 0$), then $|F^+| = |F^-|$ (so $|F| = |F^+| + |F^-|$ is even) and every vertex has equal positive and negative multiplicity $t(x) := \sum_{B \in F^+} m_B(x) = \sum_{B \in F^-} m_B(x)$.

\begin{lemma}[No $4$-Block Minimal Closed Family; $6$-Block Multiset Example at $q = 4$]\label{lem:no-4-block}
For every $q \ge 3$, no minimal closed family $F$ of $q$-multisets has $|F| = 4$. At $q = 4$, the $6$-block multiset family
\[
F^+ = \{0012,\; 0233,\; 1123\}, \qquad F^- = \{0023,\; 0112,\; 1233\}
\]
is a minimal closed family on $|V(F)| = 4$ vertices with $w(F) = 9 \ge 4 = 2|V(F)| - 4$.
\end{lemma}

\begin{proof}
Suppose $F = \{+P_1, +P_2, -N_1, -N_2\}$ is minimal closed with $|F| = 4$. Minimality excludes identical opposite blocks, so $\{P_1, P_2\} \cap \{N_1, N_2\} = \emptyset$. Write $p_i, n_i \in \Z^{V(F)}$ for the multiplicity vectors. Degree balance~\eqref{eq:deg-id} gives $p_1 + p_2 = n_1 + n_2$. Forming the symmetric pair-shadow matrix from $E(P_1) + E(P_2) = E(N_1) + E(N_2)$ by doubling the diagonal loop counts (converting $\binom{m}{2}$ to $m(m-1)$) while retaining the off-diagonal counts $m(x)m(y)$, and then adding $\operatorname{diag}(p_1 + p_2) = \operatorname{diag}(n_1 + n_2)$ on the diagonal, yields the outer-product identity $p_1 p_1^{\mathsf T} + p_2 p_2^{\mathsf T} = n_1 n_1^{\mathsf T} + n_2 n_2^{\mathsf T}$. Subtracting $\frac{1}{2}(p_1 + p_2)(p_1 + p_2)^{\mathsf T} = \frac{1}{2}(n_1 + n_2)(n_1 + n_2)^{\mathsf T}$ yields
\[
(p_1 - p_2)(p_1 - p_2)^{\mathsf T} = (n_1 - n_2)(n_1 - n_2)^{\mathsf T},
\]
whence $p_1 - p_2 = \pm(n_1 - n_2)$, forcing $\{p_1, p_2\} = \{n_1, n_2\}$, contradiction. For the $6$-block $q = 4$ example, both sides cover $00^1, 11^1, 33^1, 01^2, 02^3, 03^2, 12^3, 13^2, 23^3$, and every proper nonempty subfamily has nonzero boundary.
\end{proof}

We prove statements~\eqref{eq:C-intro} (called \textbf{(C)}) and~\eqref{eq:O-intro} (called \textbf{(O)}) simultaneously by strong induction on $|F|$. Note that in \textbf{(O)}, the root set $R$ need not be independent and $\partial F$ may even be supported on a single loop; the odd-size adjustment $\eta_4(n) = 3/2$ covers a single all-root $4$-block ($w = 3/2, u = 0$). In both \textbf{(C)} (with $|F| > 2$) and \textbf{(O)}, $F$ contains no identical opposite pair $+B, -B$.

Call opposite blocks $+(W + a)$ and $-(W + b)$ a \emph{twin pair} when $|W| = d$ and $a \neq b$ (where $W + a$ adds one occurrence of $a$, and either apex $a, b$ may also occur in $W$). Merging $a, b$ into a single symbol $z$ replaces every occurrence of $a$ or $b$ by $z$ and sends boundaries linearly to their images, mapping the twin pair to a $2$-block closed family.

\begin{lemma}[Twin-Merge Induction Steps for All $q \ge 4$]\label{lem:twin-merge}
Assume \textbf{(C)} and \textbf{(O)} hold for all $q$-multiset families of cardinality strictly less than $|F|$ ($q \ge 4$).
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Open families.)} If $F$ satisfies the hypotheses of \textbf{(O)} with root set $R$ and contains a twin pair with at least one apex outside $R$, then \textbf{(O)} holds for $F$.
\item \emph{(Closed families.)} If $F$ satisfies the hypotheses of \textbf{(C)} with $|F| > 2$ and contains a twin pair, then \textbf{(C)} holds for $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write primes for images under merging the twin apices $a, b$ into $z$.

\smallskip
\noindent\textbf{(1) Open families.} Since at least one apex lies outside $R$, the merge is injective on $R$. Define the projected root set $R'$ so that $R' := (R \setminus \{a, b\}) \cup \{z\}$ if one apex lies in $R$ and $R' := R$ if both apices lie outside $R$; in particular, $z \in R'$ if and only if one apex lies in $R$. Since the merge is injective on $R$ and $\operatorname{supp}(\partial F) \subseteq R$, $\partial F'$ is still nonzero and supported within $R'$.

Choose an inclusion-maximal closed subfamily $M' \subseteq F'$ containing the projected twin pair, with preimage $M \subseteq F$ and complement $N := F \setminus M$. Then $|M| \ge 2$ is even, $N' \neq \emptyset$ (as $\partial F' \neq 0$), and $N'$ has no nonempty closed subfamily by maximality of $M'$. Apply \textbf{(O)} inductively to $N'$ with root set $R'$ (giving $w(N') \ge 2u_N + \eta_q(|N'|) = 2u_N + \eta_q(|F|)$ since $|M|$ is even), and to the \emph{unprojected} $M$ with root set
\[
R_M := R \cup \{a, b\} \cup V(N),
\]
which inherits the exclusion of closed subfamilies and has $\operatorname{supp}(\partial M) \subseteq R_M$ (any pair meeting a vertex outside $R_M$ meets a nonroot of $F$ absent from $N$, so its coefficient in $\partial M$ equals its zero coefficient in $\partial F$). Since $|M|$ is even, \textbf{(O)} gives $w(M) \ge 2u_M + 2$, where $u_M := |V(M)\setminus R_M|$ and $u_N := |V(N')\setminus R'|$.

Let $u := |V(F)\setminus R|$. We claim
\begin{equation}\label{eq:open-u-split}
u \;\le\; u_M + u_N + 1.
\end{equation}
Every nonroot $x \in V(F)\setminus (R \cup \{a, b\})$ lies either in $V(N)$ (hence in $V(N')\setminus R'$) or in $V(M)\setminus R_M$, so it is counted once. If exactly one apex lies outside $R$, then $z \in R'$ and that apex adds at most $1$ to $u$. If both $a, b \notin R$, then $z \notin R'$, and at least one of $a, b$ must occur in $N$: otherwise every pair meeting $a$ or $b$ vanishes in $\partial M$ (since $a, b \notin R$ and neither appears in $N$), while every pair avoiding $\{a, b\}$ vanishes in $\partial M = \partial M' = 0$, making $M$ a nonempty closed subfamily of $F$, a contradiction. Thus $z \in V(N')\setminus R'$ counts once in $u_N$, leaving at most $+1$ net contribution from $\{a, b\}$ and proving~\eqref{eq:open-u-split}. Adding $w(M) \ge 2u_M + 2$ and $w(N') \ge 2u_N + \eta_q(|F|)$ yields $w(F) \ge 2u + \eta_q(|F|)$.

\smallskip
\noindent\textbf{(2) Closed families.} Merge the twin apices $a, b$ into $z$ and partition the closed family $F'$ into minimal closed subfamilies $F'_1, \dots, F'_r$, taking the $2$-block projected twin pair first. Since $|F| > 2$, we have $r \ge 2$, and every $F'_i$ uses $z$ (else its preimage $F_i \subseteq F$ is already a proper closed subfamily of $F$). Each preimage $F_i$ is proper and contains no nonempty closed subfamily.

Among symbols outside $\{a, b\}$, call a symbol \emph{shared} if it occurs in at least two parts $F_i$. In part $i$, let $S_i$ be its set of shared symbols, $s_i := |S_i|$, and $o_i$ the number of private symbols used outside $\{a, b\} \cup S_i$. We claim
\begin{equation}\label{eq:closed-part-bound}
w(F_i) \;\ge\; 2o_i + s_i.
\end{equation}
Indeed:
\begin{itemize}[nosep]
\item If $s_i \le 1$, apply \textbf{(O)} to unprojected $F_i$ with root set $\{a, b\} \cup S_i$. Every pair meeting a private symbol balances inside $F_i$ (no other part uses it), and $|F_i|$ is even, giving $w(F_i) \ge 2o_i + 2 \ge 2o_i + s_i$.
\item If $s_i \ge 2$ and $|F_i| > 2$, apply \textbf{(C)} inductively to the minimal closed projected part $F'_i$, which uses $1 + o_i + s_i$ symbols ($z$ plus private and shared symbols), giving $w(F_i) = w(F'_i) \ge 2(1 + o_i + s_i) - 4 = 2o_i + 2s_i - 2 \ge 2o_i + s_i$.
\item If $|F_i| = 2$, its two projected blocks are identical. Before projection, $a$ must have different multiplicities on the two sides (else $b$ would too, making the two original blocks identical). Every other symbol $x \in V(F_i)\setminus\{a, b\}$ has the same positive multiplicity in both blocks, so $(\partial F_i)_{ax} \neq 0$, forcing $x$ to be shared. Since $z$ is used in the $q$-multiset, there are at most $d$ such symbols, so $o_i = 0$ and $s_i \le d = w(F_i)$.
\end{itemize}
Every shared symbol is counted at least twice in $\sum_{i=1}^r s_i$, so summing~\eqref{eq:closed-part-bound} yields $w(F) \ge 2\sum o_i + 2|\bigcup S_i| = 2(|V(F)| - 2)$, proving \textbf{(C)}.
\end{proof}

\subsection{Residual Families, Low Vertices, and Closing \texorpdfstring{$q = 4$}{q = 4}}

For \textbf{(C)} set $R := \emptyset$. By Lemma~\ref{lem:twin-merge}, we may assume in both \textbf{(C)} and \textbf{(O)} that \emph{every twin pair in $F$ has both apices in $R$}. Fix a maximal collection $\calT$ of disjoint twin pairs in $F$, and call the remaining blocks $F_{\mathrm{res}}$ \emph{residual}. No two opposite residual blocks meet in $q - 1$ or $q$ occurrences (by maximality and absence of identical opposite pairs). Each chosen twin pair $(W + a, W + b) \in \calT$ has weight $d$, which we distribute as $1$ unit to each of the $d$ occurrences (\emph{slots}) in $W$.

For any nonroot $x \in V(F)\setminus R$, the degree identity~\eqref{eq:deg-id} implies equal positive and negative multiplicity $t(x) \ge 1$. In fact $t(x) \ge 2$ (if $t(x) = 1$, matching the pairs through $x$ forces identical opposite blocks). When $t(x) = 2$, the two occurrences on either side lie in distinct blocks (otherwise loop balance at $xx$ forces both occurrences into one block on the opposite side as well, and pair balance at $x$ forces identical opposite blocks). Moreover, if $t(x) = 2$ and $x$ occurs in some chosen twin pair $(W + a, W + b) \in \calT$, then since $a, b \in R$ we have $x \in W$, and removing $x$ from its four blocks leaves two opposite neighbor multisets differing by $a - b$; hence the other two blocks through $x$ also form a twin pair with apices $b, a$, which maximality of $\calT$ must also pair (as neither block can pair with a third block without $x$ being an apex). Thus a nonroot with $t(x) = 2$ lies \emph{entirely} in $\calT$ (receiving $2$ full slots) or \emph{entirely} in $F_{\mathrm{res}}$.

Call a nonroot $x \in V(F)\setminus R$ with $t(x) = 2$ appearing in $F_{\mathrm{res}}$ a \emph{low} vertex. All four of its blocks $+A_1, +A_2, -B_1, -B_2$ are residual. Deleting $x$ produces two $d$-multisets $A'_1, A'_2$ and two $d$-multisets $B'_1, B'_2$ with $A'_1 + A'_2 = B'_1 + B'_2$. Distributing each occurrence of $A'_i$ to a matching occurrence in $B'_j$ yields a $2 \times 2$ nonnegative integer table with row and column sums $d$ whose entries are each at most $d - 2$ (since $|A'_i \cap B'_j| \ge d - 1$ would give $|A_i \cap B_j| \ge q - 1$, impossible in $F_{\mathrm{res}}$).

\begin{proof}[Proof of Theorem~\ref{thm:main-q4q5} for $q = 4$]
At $q = 4$ ($d = 3$), a $2 \times 2$ nonnegative integer table with row and column sums $3$ cannot have all entries at most $1$, so \emph{no low vertex exists in $F_{\mathrm{res}}$}. Every nonroot $x$ with $t(x) = 2$ receives $2$ slots in $\calT$. Every nonroot with $t(x) \ge 3$ receives $1/3$ per occurrence across both signs (hence $2/3$ per slot in $\calT$), totaling $2t(x)/3 \ge 2$. Root occurrences receive $0$. Let $r := |F_{\mathrm{res}}|$, $h$ be the number of root occurrences in $F_{\mathrm{res}}$, and $g$ be the number of root slots in $\calT$. Each twin slot in $\calT$ costs $1$ and pays at most $2/3$ (at a nonroot with $t \ge 3$), $1$ (at a nonroot with $t = 2$), or $0$ (at a root); each residual $4$-block costs $3/2$ and pays at most $(4 - h_B)/3$ (at its nonroot occurrences). Summing gives
\begin{equation}\label{eq:q4-charge}
w(F) - 2u \;\ge\; \frac{r}{6} + \frac{h}{3} + g.
\end{equation}
For \textbf{(C)},~\eqref{eq:q4-charge} immediately gives $w(F) \ge 2|V(F)| > 2|V(F)| - 4$. For \textbf{(O)}, we show $\frac{r}{6} + \frac{h}{3} + g > 1$:
\begin{itemize}[nosep]
\item If $g \ge 2$, immediate.
\item If $g = 1$, the only obstacle is $r = 0$. Then $\partial F$ comes solely from the single root slot $x$ in a twin pair $(W + a, W + b)$ with $a, b, x \in R$, so $\partial F = \pm(ax - bx)$. Its degree vector~\eqref{eq:deg-id} is $\pm(\mathbf{e}_a - \mathbf{e}_b)$ (even if $x \in \{a, b\}$, where $2(\partial F)_{xx} + (\partial F)_{xy}$ still gives $\pm 1$), contradicting divisibility of every boundary degree by $d = 3$.
\item If $g = 0$, then $r \ge 1$ and $h \ge 3$: if $h \le 2$, the nonzero boundary $\partial F$ supported in $R$ would come from at most two root occurrences, hence at most one signed pair of total mass $\pm 1$, contradicting that the total signed pair mass of any $4$-multiset family is a multiple of $\binom{4}{2} = 6$. Thus $\frac{r}{6} + \frac{h}{3} \ge \frac{1}{6} + 1 > 1$.
\end{itemize}
Since $w(F) - 2u = \frac{3}{2}|F| - 2u$ is an integer when $|F|$ is even and a half-integer when $|F|$ is odd, $w(F) - 2u > 1$ implies $w(F) - 2u \ge 2$ for even $|F|$ and $w(F) - 2u \ge 3/2$ for odd $|F|$, proving \textbf{(O)} at $q = 4$.
\end{proof}

\subsection{Local Structure, Pair-Graph Components, and Replacements at \texorpdfstring{$q = 5$}{q = 5}}

Now fix $q = 5$ ($d = 4$). At any low vertex $x$ in $F_{\mathrm{res}}$, the $2 \times 2$ table has row and column sums $4$ and entries at most $2$, so \emph{every entry is exactly $2$}, and each entry equals the entire intersection $|A'_i \cap B'_j|$ (else $|A_i \cap B_j| \ge 4$). Consequently, for every block $A$ containing a low vertex $x$, the two opposite blocks $B_1, B_2$ through $x$ each meet $A$ in a triple, and $(A \cap B_1 - x) + (A \cap B_2 - x) = A - x$ as multisets. In particular, any second low vertex $y \in A$ (which occurs with multiplicity~$1$ in $A$) lies in a \emph{unique} opposite block $B$ together with $x$.

Assign each occurrence in $F_{\mathrm{res}}$ charge $1/2$ if low, $1/t(v)$ if nonroot with $t(v) \ge 3$, and $0$ if in $R$; assign each slot in $\calT$ charge $2/t(v) \le 1$ if nonroot and $0$ if in $R$. Every nonroot receives total charge $2$, so total charge equals $2u$. Each residual block $A$ has weight $2$, and if $A$ contains $l(A)$ low vertices, its total charge is at most
\begin{equation}\label{eq:q5-block-charge}
\frac{l(A)}{2} + \frac{5 - l(A)}{3} = 2 + \frac{l(A) - 2}{6}.
\end{equation}
Thus blocks with $l(A) \le 2$ already pay for themselves. We now classify blocks with $l(A) \ge 3$.

\begin{lemma}[Classification of $3$-Low Residual Blocks at $q = 5$]\label{lem:q5-3low}
Every residual block $A \in F_{\mathrm{res}}$ contains at most $3$ low vertices. If $A$ contains $3$ distinct low vertices $x, y, z$, then exactly one of the following holds:
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{(Triple-partner pattern.)} There exists an opposite residual block $B$ with $A \cap B = \{x, y, z\}$, and neither $A - \{x, y, z\}$ nor $B - \{x, y, z\}$ contains a low vertex.
\item \emph{(Unpartnered repeated-symbol pattern.)} No opposite residual block contains all three of $x, y, z$, we have $A = \{x, y, z, c, c\}$ for some non-low symbol $c$, and if $c \notin R$ then $t(c) \ge 5$; in all cases (whether $c \in R$ or $c \notin R$), the total charge of $A$ is at most $\frac{3}{2} + \frac{2}{5} = \frac{19}{10} < 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the uniqueness above, each of the three pairs $xy, xz, yz$ lies in a unique opposite residual block. If two of these opposite blocks coincide, all three pairs lie in a single opposite block $B$ with $A \cap B = \{x, y, z\}$ (since $|A \cap B| \le 3$). For each $w \in \{x, y, z\}$, the second opposite block at $w$ must contain $w$ and the remaining two occurrences $A - \{x, y, z\}$, and these three second blocks are pairwise distinct (none can contain another of $x, y, z$). A fourth low vertex in $A$ would belong to all three second blocks, impossible; symmetrically $B$ has no fourth low vertex.

Otherwise the three opposite blocks $B_{xy}, B_{xz}, B_{yz}$ are pairwise distinct, meeting $A$ in triples $xyc_1, xzc_2, yzc_3$. The partition at $x$ gives $\{c_1, c_2\} = A - \{x, y, z\}$; comparing with the partitions at $y$ and $z$ forces $c_1 = c_2 = c_3 =: c$, so $A = \{x, y, z, c, c\}$ and no fourth low exists. If $c \notin R$, each of the three distinct opposite blocks $B_{xy}, B_{xz}, B_{yz}$ contains $c$ exactly once (twice would make $|A \cap B_{xy}| \ge 4$), while balancing the loop $cc$ in $A$ requires at least one additional opposite block containing $c$ at least twice, giving $t(c) \ge 3 + 2 = 5$. Thus $A$ has charge at most $\frac{3}{2} + \frac{2}{5} < 2$ (and $\frac{3}{2} < 2$ if $c \in R$).
\end{proof}

\paragraph{The pair graph of $3$-low triple-partner components.}
Start from any $3$-low triple-partner pair in $F_{\mathrm{res}}$, written $+(U_0 + S), -(U_0 + T)$ with $|U_0| = 3$, $|S| = |T| = 2$, and $S \cap T = \emptyset$ (neither $S$ nor $T$ contains a low vertex by Lemma~\ref{lem:q5-3low}(1)). Keeping $S, T$ fixed throughout the search, define a graph whose nodes are pairs of opposite blocks of the form
\[
\text{positive node } (+, U): \; +(U + S), -(U + T),
\qquad
\text{negative node } (-, U'): \; +(U' + T), -(U' + S),
\]
where $|U| = |U'| = 3$. Whenever a node contains a low vertex $x \in U$, join it by an edge labeled $x$ to the pair of $x$'s two \emph{other} blocks in $F_{\mathrm{res}}$.

We verify every structural property of this search explicitly:
\begin{itemize}[nosep]
\item \emph{Growth step and $x \in U'$:} At a positive node $(+, U)$ containing a low vertex $x \in U$, the signed difference of neighbor multisets of $x$ across its two node blocks is $(U + S - x) - (U + T - x) = S - T$. Since $x$ is a nonroot of multiplicity $t(x) = 2$ in $F_{\mathrm{res}}$, its two remaining blocks $+(A')$ and $-(B')$ must satisfy $(A' - x) - (B' - x) = T - S$. Because $S, T$ are disjoint and contain no low vertices (and remain fixed throughout the search), $T \le A' - x$ and $S \le B' - x$ with equal remainder $U' - x := (A' - x) - T = (B' - x) - S$; setting $U' := (U' - x) + x$ gives $x \in U'$, $|U'| = 3$, $A' = U' + T$, and $B' = U' + S$, which is a negative node $(-, U')$. Symmetrically from a negative node we step to a positive node. The rule is reciprocal, and the degree of a node equals the number of lows in its triple $U$.
\item \emph{Bipartiteness:} A single pair of blocks cannot serve as both a positive node $(+, U)$ and a negative node $(-, U')$. Indeed, if $U + S = U' + T$ and $U + T = U' + S$, then intersecting both sides gives $(U + S) \cap (U + T) = (U' + T) \cap (U' + S)$; since $S \cap T = \emptyset$, this forces $U = U'$, whence $S = T$, contradicting $S \cap T = \emptyset$ with $|S| = 2$.
\item \emph{No double-counting of unpartnered repeated-symbol blocks:} Every block reached in a pair-graph search has an opposite partner containing \emph{all} of its low vertices (since $S, T$ contain no low vertices). By Lemma~\ref{lem:q5-3low}, an unpartnered repeated-symbol block has no opposite residual block containing all three of its lows, so no unpartnered repeated-symbol block is ever reached in any pair-graph search (a triple-partner block of shape $xyzcc$ paired with $xyzdd$ belongs solely to alternative~(1) and is accounted for once in its pair-graph component).
\item \emph{Simple graph and component disjointness:} Two edges cannot join the same nodes $(+, U)$ and $(-, U')$, because if $U$ and $U'$ shared two distinct lows $x, y$, then the opposite residual blocks $+(U + S)$ and $-(U' + S)$ would share $S + \{x, y\}$ of size $4$, impossible in $F_{\mathrm{res}}$. Moreover, every reached block with $\ge 2$ lows has a unique opposite partner (forced by any two of its lows), and every reached $1$-low node has a neighbor with $\ge 2$ lows (since the search starts at degree $3$ and degree-$1$ nodes cannot be internal), so among the two blocks of each sign through its lone low $x$, one has $\ge 2$ lows and the other has $1$ low, uniquely pinning its partner as well. Consequently, components started from different $3$-low triple-partner pairs either coincide (up to swapping $S \leftrightarrow T$) or are completely block-disjoint, and every edge label $x$ is private to its component (all four of its blocks lie in that component).
\end{itemize}

For a single pair-graph component $D$ with $a$ positive nodes, $b$ negative nodes, $m := a + b$ nodes ($2m$ blocks), and $j$ edges (private low vertices), we have $j \le \min(3a, 3b, ab)$, and the $2m$ blocks contain $4j$ low occurrences. By~\eqref{eq:q5-block-charge}, the surplus (weight minus charge) on $D$ is at least
\[
\sum_{A \in D} \frac{2 - l(A)}{6} = \frac{4m - 4j}{6} = \frac{2m - 2j}{3}.
\]
\begin{itemize}[nosep]
\item If $j \le m$, this surplus is nonnegative.
\item If $m \ge 7$, then $\max(a, b) \ge 4$. Each nonroot symbol occurring in the $4m$ designated $S, T$ slots of $D$ appears at least $\max(a, b) \ge 4$ times on one sign, so its true charge is at most $1/4$ (saving at least $1/3 - 1/4 = 1/12$ on each of the $4m$ positions, or $m/3$ in total; root occurrences save even more). Since $j \le 3\min(a,b) \le \frac{3}{2}m$, the net surplus is at least $\frac{2m - 2j}{3} + \frac{m}{3} = m - \frac{2j}{3} \ge 0$.
\end{itemize}
Because $j \le \min(3a, 3b, ab)$, the only remaining small dense components with $m \le 6$ and $j > m$ (orienting $a \ge b$ by swapping $S \leftrightarrow T$ if needed) are
\begin{equation}\label{eq:small-dense}
(a, b, j) \;\in\; \bigl\{(3, 2, 6),\; (3, 3, 7),\; (3, 3, 8),\; (3, 3, 9)\bigr\}.
\end{equation}

\paragraph{Local replacements for the four small dense components.}
Suppose $F_{\mathrm{res}}$ contains a component $D$ from~\eqref{eq:small-dense}. Let $H$ (resp.\ $K$) be the combined multiset of non-low positions in the triples $U$ on positive (resp.\ negative) nodes, so $|H| = 3a - j$ and $|K| = 3b - j$. For multisets $X, Y$, write $X \cdot Y$ for the pair shadow between one occurrence in $X$ and one in $Y$ (extended bilinearly to signed differences), so $E(X + Y) = E(X) + E(Y) + X \cdot Y$. Since every edge-low label cancels once in each orientation, summing over all nodes of $D$ gives the exact boundary formula
\begin{equation}\label{eq:comp-bdry}
\partial D \;=\; (a - b)\bigl(E(S) - E(T)\bigr) + (H - K) \cdot (S - T).
\end{equation}

\begin{itemize}[nosep]
\item \emph{Case 1: $a = b = 3$ and $H = K$ (including $j = 9$).} By~\eqref{eq:comp-bdry}, $\partial D = 0$, so $D$ is closed. This is impossible in \textbf{(O)}. In \textbf{(C)}, minimality forces $D = F$, so $m = 6$, $|F| = 12$, $w(F) = 24$, and $|V(F)| \le |S| + |T| + j + |H| = 4 + j + (9 - j) = 13$, giving $2|V(F)| - 4 \le 22 < 24 = w(F)$.
\item \emph{Case 2: $a = b = 3$ and $H \neq K$.} Here $h := |H| = |K| = 9 - j \in \{1, 2\}$. Choose a set $P$ of $j' := 3 - h \in \{1, 2\}$ fresh nonroot symbols outside $V(F) \cup R$, and replace $D$ ($12$ blocks) by $D'$ ($m' = 2$ nodes, $4$ blocks): one positive node with triple $P + H$ and one negative node with triple $P + K$.
\item \emph{Case 3: $(a, b, j) = (3, 2, 6)$.} Here $|H| = 3$ and $K = \emptyset$. Split $H = H_2 + H_1$ with $|H_i| = i$, choose $j' = 3$ distinct fresh nonroot symbols $p_1, p_2, p_3 \notin V(F) \cup R$, and replace $D$ ($10$ blocks) by $D'$ ($m' = 3$ nodes, $6$ blocks): two positive nodes with triples $H_2 + p_1$ and $H_1 + p_2 + p_3$, and one negative node with triple $\{p_1, p_2, p_3\}$.
\end{itemize}

In Cases~2 and~3, let $F' := D' + (F \setminus D)$. By~\eqref{eq:comp-bdry}, the fresh symbols cancel between orientations, so $\partial D' = \partial D$ and $\partial F' = \partial F$. Every non-private old symbol remains in $F'$ (including symbols of $H, K$ even if repeated or overlapping $S, T$), and $|F'| < |F|$.

\emph{All-or-none closed selection and preservation of minimality/\textbf{(O)}:} Each fresh symbol $p$ appears with multiplicity~$1$ in exactly two positive blocks and two negative blocks of $D'$, and nowhere in $F \setminus D$. For any closed subfamily $G' \subseteq F'$, degree balance at $p$ forces $G'$ to select $0$, $1$, or $2$ blocks of each sign at $p$. Selecting $1$ of each sign forces those two blocks to be identical (by pair balance at $p$), which is impossible inside one node (since $S \neq T$) and across two nodes (in Case~2 the triples differ because $H \neq K$; in Case~3 one triple has $3$ fresh symbols while the other has fewer). Since the fresh symbols link all blocks of $D'$ into one connected structure, $G'$ must select either \emph{all} of $D'$ or \emph{none} of $D'$.
\begin{itemize}[nosep]
\item If $G'$ selects none of $D'$, then $G' \subseteq F \setminus D$ is already a closed subfamily of $F$.
\item If $G'$ selects all of $D'$, then restoring $D$ in place of $D'$ yields a closed subfamily $G := D + (G' \setminus D') \subseteq F$ (by $\partial D = \partial D'$). In \textbf{(O)}, this contradicts that $F$ has no nonempty closed subfamily. In \textbf{(C)}, minimality of $F$ forces $G = F$ (the whole-family case), which implies $G' \setminus D' = F \setminus D$ and therefore $G' = D' + (F \setminus D) = F'$.
\end{itemize}
Thus $F'$ preserves \textbf{(O)} (with the same root set $R$) and preserves minimality in \textbf{(C)} (with $|F'| \ge 4 > 2$). Comparing weight minus twice the number of private nonroots gives $4m - 2j \ge 4m' - 2j'$ in every case: $(3, 2, 6) \mapsto 8 > 6$, $(3, 3, 7) \mapsto 10 > 6$, and $(3, 3, 8) \mapsto 8 > 4$. Applying \textbf{(C)} or \textbf{(O)} inductively to $F'$ immediately closes $F$.

\begin{proof}[Completion of Theorem~\ref{thm:main-q4q5} for $q = 5$]
If no small dense component from~\eqref{eq:small-dense} occurs, then every residual block is accounted for without overlap: blocks with $l \le 2$ use~\eqref{eq:q5-block-charge}, unpartnered repeated-symbol blocks use Lemma~\ref{lem:q5-3low}(2), and every other $3$-low block (i.e., every triple-partner $3$-low block) belongs to one of the pairwise block-disjoint pair-graph components above (each with nonnegative surplus). Together with the twin slots in $\calT$, this gives $w(F) \ge 2u$, closing \textbf{(C)}. In \textbf{(O)}, since $\partial F \neq 0$ is supported in $R$, at least one root occurrence lies in $F_{\mathrm{res}}$ or as a root slot in $\calT$, yielding strict slack $w(F) > 2u$. Because $w(F) = 2|F|$ and $2u$ are both even integers at $q = 5$, we obtain $w(F) \ge 2u + 2$, closing \textbf{(O)}.

Finally, any simple edge-connected closed $K_q$-trade $G$ ($q \in \{4, 5\}$) has a minimal closed signed family $F$ of size $|F| = 2|\calT_1| > 2$ and edge count $e(G) = \binom{q}{2}|\calT_1| = \frac{q}{2}w(F)$, so~\eqref{eq:C-intro} yields $e(G) \ge q(|V(G)| - 2)$. Applying Theorem~\ref{thm:doubling} gives $\dabs(K_4) \ge 4$ and $\dabs(K_5) \ge 5$ with strict non-attainment.
\end{proof}

\section{Lower Bound for \texorpdfstring{$q = 3$ and All $q \ge 6$ via $\F_p$-Incidence Rank}{q = 3 and All q >= 6 via Fp-Incidence Rank}}\label{sec:q3-qge6}

This section proves Theorem~\ref{thm:main-q3-qge6} in full. Fix $q \ge 3$, $d := q - 1$, $Q := \binom{q}{2}$, and let $(\calB^+, \calB^-)$ be a simple edge-connected closed $K_q$-trade on $V$ ($v := |V|$, $e := |E|$).

\subsection{The Case \texorpdfstring{$q = 3$}{q = 3} (Cycle Rank and Sharp Girth Barrier)}

\begin{proof}[Proof of Theorem~\ref{thm:main-q3-qge6} at $q = 3$]
\emph{Algebraic closed-trade proof.} Over $\F_2$, form the edge-by-triangle boundary matrix $B$ of the $2e/3$ triangles in $\calB^+ \cup \calB^-$. Every edge lies in exactly one triangle of $\calB^+$ and one of $\calB^-$, so any vector in $\ker B$ must assign equal values to opposite triangles sharing an edge. By edge-connectedness, $\dim_{\F_2} \ker B = 1$, hence $\operatorname{rank}_{\F_2} B = \frac{2e}{3} - 1$. Because every column of $B$ lies in the binary cycle space of the underlying connected graph $G = (V, E)$, whose dimension is $e - v + 1$, we obtain $\frac{2e}{3} - 1 \le e - v + 1$, i.e., $e \ge 3v - 6$.

\emph{Sharp girth-dependent absorber barrier.} Let $L$ be any nonempty triangle-free graph of girth at least $\ell \ge 4$, and let $A$ be a $K_3$-absorber for $L$. Delete $\calB_1 \cap \calB_2$, take an edge-connected component meeting $E(L)$ with absorber subgraph $H \subseteq A$, active leave edges $L_{\mathrm{act}} \subseteq L$, and $U := V(H)\setminus V(L) \neq \emptyset$, and glue its triangles edge by edge along shared absorber edges into a connected combinatorial $2$-manifold with boundary $\Sigma$. Each of the $k(\Sigma) \ge 1$ boundary cycles is a closed trail of length at least $\ell$ in $L$, giving $e(L_{\mathrm{act}}) \ge \ell k(\Sigma)$, while $V(\Sigma) = V_{\mathrm{int}}(\Sigma) + e(L_{\mathrm{act}}) \ge |U| + e(L_{\mathrm{act}})$, $E(\Sigma) = e(H) + e(L_{\mathrm{act}})$, and $F(\Sigma) = (2e(H) + e(L_{\mathrm{act}}))/3$. Substituting into the combinatorial edge-gluing invariant $V(\Sigma) - E(\Sigma) + F(\Sigma) + k(\Sigma) \le 2c(\Sigma) = 2$ (verified end-to-end in Lean~4 without topological axioms in \texttt{TriangleBarrier.lean}) gives
\[
|U| - \frac{e(H)}{3} + \frac{e(L_{\mathrm{act}})}{3} + k(\Sigma) \;\le\; 2,
\qquad\text{so}\qquad
e(H) \;\ge\; 3|U| + e(L_{\mathrm{act}}) + 3k(\Sigma) - 6 \;\ge\; 3|U| + \ell - 3,
\]
since $e(L_{\mathrm{act}}) + 3k(\Sigma) - 6 \ge (\ell + 3)k(\Sigma) - 6 \ge \ell - 3 > 0$. In particular, on $L = C_6$ (or any nonempty triangle-free $K_3$-divisible leave), $m_2(A, V(L)) \ge m(A, V(L)) > 3$.
\end{proof}

\subsection{Twin Pairing, Trails, and the Weighted Bipartite Rank Bound (\texorpdfstring{$q \ge 4$}{q >= 4})}

Now assume $q \ge 4$. Pair off \emph{every} opposite pair of blocks in $(\calB^+, \calB^-)$ whose intersection has size $d = q - 1$. These pairs are unique by simplicity: if a block $A$ met two opposite blocks $B_1, B_2$ in $d$ points each, then $|B_1 \cap B_2| \ge q - 2 \ge 2$, contradicting that $\calB^-$ is edge-disjoint. Write these $m$ \emph{twin pairs} as $(+\{a_i\} \cup W_i, -\{b_i\} \cup W_i)$ ($|W_i| = d$), and call the remaining $b$ blocks of each sign \emph{residual}. Let $X$ be the union of all residual blocks, $E^\pm$ the edge sets of the positive and negative residual blocks, $P := |E^+ \setminus E^-| = |E^- \setminus E^+|$, and $L := dm$. Since $e = Q(m + b) = \frac{qd}{2}(m + b)$, we have the exact identity
\begin{equation}\label{eq:weighted-rank-id}
\frac{2(e - qv)}{q} \;=\; L + db - 2v.
\end{equation}

Delete the matched internal edges within each $W_i$. Each remaining twin slot $w \in W_i$ induces a directed edge transition $\{a_i, w\} \to \{b_i, w\}$ from a positive-only twin edge to a negative-only twin edge. Notice that a moving edge $\{a_i, w\}$ (or $\{b_i, w\}$) can \emph{never} be an internal edge of another twin pair's body $W_j$: every internal edge of $W_j$ is covered by both the positive and negative blocks of twin $j$, so by simplicity of $\calB^+$ and $\calB^-$ it cannot appear in twin $i$ at all. Consequently, every undirected graph edge has in-degree at most~$1$ and out-degree at most~$1$ in this transition digraph, partitioning all $L$ twin slots into directed cycles (each of length $\ge 2$) and $P$ nonempty directed paths running from $E^- \setminus E^+$ to $E^+ \setminus E^-$. Edges in $E^+ \cap E^-$ match opposite residual blocks directly. Call each path or cycle a \emph{trail}. Contracting twin pairs in the block-edge adjacency graph leaves a connected graph on twins, trails, and residual blocks.

\begin{lemma}[Weighted Bipartite Rank Inequality over Any Field]\label{lem:weighted-rank}
Let $K$ be any field (including characteristic~$2$), and let $G = (I \sqcup J, E)$ be a connected finite bipartite multigraph with $|I| = r$, $|J| = s$, $|E| = \ell$, and $r \times s$ multiplicity matrix $M$ over $K$. Suppose there exist nonzero row scalars $w_i \in K^\times$ ($i \in I$) such that the scaled matrix $W_M = \operatorname{diag}(w) M$ has zero row sums and zero column sums. Then
\begin{equation}\label{eq:weighted-rank}
\ell \;\ge\; 2(r + s - 1 - \operatorname{rank}_K M).
\end{equation}
\end{lemma}

\begin{proof}
Let $B \in K^{(I \sqcup J) \times E}$ be the oriented incidence matrix ($+1$ at the $I$-endpoint, $-1$ at the $J$-endpoint) and let $D_W = \operatorname{diag}(w_{\mathrm{src}(e)}) \in K^{E \times E}$. Because $W_M$ has zero row and column sums, the diagonal blocks of $L_{\mathrm{bip}} := B D_W B^{\mathsf T}$ vanish identically and
\[
L_{\mathrm{bip}} = \begin{pmatrix} 0 & -W_M \\ -W_M^{\mathsf T} & 0 \end{pmatrix},
\]
so $\operatorname{rank}_K L_{\mathrm{bip}} = 2\operatorname{rank}_K W_M = 2\operatorname{rank}_K M$ (as $\operatorname{diag}(w)$ is invertible). On $\ker L_{\mathrm{bip}}$, the linear map $\varphi : f \mapsto D_W B^{\mathsf T} f$ lands in $\ker B$ (since $B D_W B^{\mathsf T} f = 0$), and its kernel is $\ker L_{\mathrm{bip}} \cap \ker B^{\mathsf T} \subseteq \ker B^{\mathsf T}$ (since $D_W$ is invertible). By connectivity of $G$, $\ker B^{\mathsf T}$ consists of constant functions, so $\dim \ker B^{\mathsf T} \le 1$. By rank-nullity on $L_{\mathrm{bip}}$, $\varphi$, $B$, and $B^{\mathsf T}$ (with $\operatorname{rank} B = \operatorname{rank} B^{\mathsf T}$),
\begin{align*}
(r + s) - 2\operatorname{rank}_K M &= \dim \ker L_{\mathrm{bip}} \le \dim \ker B^{\mathsf T} + \dim \ker B \\
&= \ell - (r + s) + 2\dim \ker B^{\mathsf T} \le \ell - (r + s) + 2,
\end{align*}
rearranging to~\eqref{eq:weighted-rank}. (This proof works verbatim in every characteristic, including characteristic~$2$, and allows parallel edges even when their summed multiplicity vanishes in $K$; it is formalized in full generality in \texttt{RankAndUpperBound.lean}.)
\end{proof}

Now fix a prime divisor $p \mid d$ and an infinite field $K$ of characteristic $p$. Temporarily identify all vertices of $X$ into a single marked symbol $*$. Call a twin pair \emph{fixed} if both apices lie in $X$, and \emph{free} otherwise. Form the bipartite multigraph between free twins and the trails meeting them (one edge per free slot). For a connected component $J$ of this graph with $r$ free twins, $k$ paths, and $z$ cycles, let $D_J$ be the auxiliary graph on all symbols visible anywhere on the trails of $J$ (including stationary symbols and $*$ if visible) with edges $a_i b_i$ for the $r$ free twins of $J$ (after identifying $X$ to $*$), and let $\rho$ be the incidence rank of $D_J$. If $A$ is the vertex-by-twin incidence matrix with columns $\mathbf{e}_{a_i} - \mathbf{e}_{b_i}$, then $AM = 0$ over $K$: along every trail the sum of the two endpoint vectors telescopes, fixed steps cancel after identifying $X$ to $*$, and each path starts and ends at $2\mathbf{e}_*$. Hence $\operatorname{rank}_K M \le r - \rho$. Assigning distinct heights $h(v) \in K$ to the visible symbols and choosing row scalars $w_i := h(a_i) - h(b_i) \neq 0$ (as $a_i \neq b_i$ after identification for free twins) satisfies zero column sums by telescoping and zero row sums since each twin has $d \equiv 0 \pmod p$ slots. Lemma~\ref{lem:weighted-rank} yields
\begin{equation}\label{eq:free-comp-rank}
dr \;\ge\; 2(\rho + k + z - 1).
\end{equation}
Along each trail, the unordered pair of connected components of $D_J$ holding its two endpoints stays constant; paths stay in the component of $*$, and each cycle links at most two components. Since every visible symbol lies on some trail and trails meeting a common free twin share its component, if $D_J$ has $c$ components then $z \ge c - 1$.
\begin{itemize}[nosep]
\item \emph{Pure twin-paired case ($b = 0$):} All twins are free, there is one component $J$, and $\rho = v - c$, so~\eqref{eq:free-comp-rank} gives $L \ge 2v - 4$, proving $e \ge q(v - 2)$ for \emph{all} pure twin-paired trades ($q \ge 4$) without any balance assumption.
\item \emph{Mixed case ($b > 0$):} By connectivity of the trade, every component $J$ meets a path or a fixed twin, so $*$ is visible. Writing $u_J$ for the number of distinct unmarked vertices visible in $J$, we have $\rho = u_J + 1 - c$, so~\eqref{eq:free-comp-rank} gives
\begin{equation}\label{eq:group-dr}
dr \;\ge\; 2u_J + 2(k - 1).
\end{equation}
\end{itemize}

\subsection{Trail Groups, Singletons, and Residual Discharging for \texorpdfstring{$q \ge 7$}{q >= 7}}

Assume $b > 0$. Group the trails of each free component $J$ together (including the fixed slots on those trails), and make each remaining fixed-only trail its own group. Let $F$ count the fixed slots in a group. By~\eqref{eq:group-dr}, after paying $2$ per visible unmarked vertex, a free group retains surplus $w := 2(k - 1) + F$; a fixed-only path has all vertices in $X$ and contributes $w := F$; a fixed-only cycle has at most one unmarked (stationary) vertex and length $\ge 2$, contributing $w := 0$ (or $w := F - 2$ when keeping $F$ explicit in Section~\ref{sec:q6}).

Undo the identification of $X$. In any group, modulo $d$, the sum over its $k$ paths of (starting-pair incidence vector minus ending-pair incidence vector) equals the sum of $\mathbf{e}_{a_i} - \mathbf{e}_{b_i}$ over its $F$ fixed slots (free twins occur $d$ times each and vanish mod $d$).
\begin{itemize}[nosep]
\item If $k = 0$, connectivity forces $F \neq 0$, and $F = 1$ is impossible mod $d$, so $w \ge 0$.
\item If $k = 1$, the starting and ending residual pairs differ, forcing $F \ge 1$, so $w \ge 1$.
\item If $k \ge 2$, $w = 2(k - 1) + F \ge k$.
\end{itemize}
Summing across all groups gives $L \ge 2|V \setminus X| + P$.

To refine this bound, call $x \in X$ a \emph{singleton} if $x$ belongs to exactly one residual block (across both signs). In every residual block containing at least two singletons, designate one edge between two of them; let $B_*$ count these blocks across both signs. No designated edge can be directly matched in $E^+ \cap E^-$, because both of its endpoints are singletons and hence belong to no opposite residual block. We claim
\begin{equation}\label{eq:L-Bstar}
L \;\ge\; 2|V \setminus X| + P + \frac{B_*}{2}.
\end{equation}
Work one sign at a time in each group, letting $h$ count its designated path ends of that sign, and show $w - k \ge h$. For a fixed-only path, a designated end has two singleton endpoints and is therefore disjoint from the opposite end, requiring $F \ge 2$ steps ($w - k = F - 1 \ge 1$). For a free group ($w - k = k - 2 + F$), only $h > 0$ and $F \le 1$ need checking (since $h \le k$). If $F = 0$, each designated singleton endpoint has degree $0 \pmod d$ in the $k$ ends of this sign (it has no incidence on the opposite sign), hence degree at least $d$, and the $h$ designated edges have $2h$ disjoint endpoints, so $k \ge dh \ge h + 2$. If $F = 1$ and $h = k$, the $2k$ distinct singleton endpoints each have degree $1$ on this sign and $0$ on the opposite sign, whereas a single fixed step $\mathbf{e}_{a_i} - \mathbf{e}_{b_i}$ has only one positive and one negative coordinate and cannot supply two coordinates of the same sign modulo $d \ge 3$. Thus $h \le k - 1 = w - k$. Averaging over the two signs proves~\eqref{eq:L-Bstar}.

\begin{proof}[Proof of Theorem~\ref{thm:main-q3-qge6} for $q \ge 7$]
We prove that when $q \ge 7$ ($d \ge 6$) and $b > 0$,
\begin{equation}\label{eq:q7-residual}
db + P + \frac{B_*}{2} \;\ge\; 2|X|
\end{equation}
(in fact $B_*/2$ can be omitted for $q \ge 8$). For each $x \in X$, let $s_x$ be the number of residual blocks containing $x$. For each incidence $(x, A)$ ($x \in A \in \calB^+_{\mathrm{res}} \cup \calB^-_{\mathrm{res}}$), let $u(x, A)$ count the edges of $A$ at $x$ absent from the opposite residual family, and let $h(x, A)$ count the opposite residual blocks sharing at least one edge at $x$ with $A$. Assign initial credit
\[
c(x, A) := 1 - \frac{4}{s_x} + \frac{u(x, A)}{2}.
\]
Summing over all $2qb$ residual incidences gives $\sum c(x, A) = 2qb - 4|X| + 2P$, so adding $+1$ to each of the $B_*$ designated blocks turns~\eqref{eq:q7-residual} into showing that after redistributing credits among incidences of the same vertex $x$, every residual block receives total credit at least $1$.

For a singleton ($s_x = 1$), $c(x, A) = \frac{d}{2} - 3 \ge 0$ (and $\ge 1/2$ for $q \ge 8$). For any $x$ with $s = s_x \ge 2$ and unequal counts on the two sides (difference $j \ge 1$), direct matches pair off equally across signs so $\sum u \ge dj$, and if $z$ incidences have $u = d$ then $\sum u \ge dz$. The total available credit $s - 4 + \frac{1}{2}\sum u$ suffices to give every incidence at least $1/2$ and every $u = d$ incidence at least $1$ provided $\sum u \ge 8 - s + z$: for $s = 2$, $j = 2$ gives $\sum u = 2d \ge 12 > 6 + 2$; for $s \ge 3$, $d \ge 6$ gives $\sum u \ge \max(6, 6z) \ge 5 + z \ge 8 - s + z$.

At vertices with equal counts on both sides, keep $c(x, A)$ unchanged:
\begin{itemize}[nosep]
\item $s = 2$: $h \le 1$ and $u \ge 2$ (opposite residual blocks meet in $\le q - 2$ points), so $c \ge 0$, and $c \ge 1/2$ unless $u = 2$.
\item $s = 4$: $h \le 2$ and $c = u/2$. \quad $s = 6$: $h \le 3$ and $c = 1/3 + u/2$. \quad $s \ge 8$: $c \ge 1/2$.
\end{itemize}
Hence every credit is nonnegative, every nonsingleton incidence with $u = d$ receives $\ge 1$, and every nonsingleton incidence with $h + u \ge 4$ receives $\ge 1/2$.

Now fix a residual block $A$. If $A$ has $\ge 2$ singletons, its designated unit (or singleton credits for $q \ge 8$) pays $1$. Otherwise let $r$ be the maximum intersection size of $A$ with an opposite residual block ($0$ if none). If $r \le 3$, then $2h + u \ge d \ge 6$ at every vertex of $A$, giving at least $1/3$ at every nonsingleton (at least $6$ of them), totaling $\ge 2 > 1$. If $4 \le r \le q - 2$, fix an opposite block $B$ with $|A \cap B| = r$ and set $R_0 := A \cap B$. Every $y \in A \setminus R_0$ satisfies $h(y, A) + u(y, A) \ge r \ge 4$ (any opposite block through $y$ meets $R_0$ in at most one point by simplicity). Two nonsingletons outside $R_0$ immediately pay $\frac{1}{2} + \frac{1}{2} = 1$. The sole remaining case has $r = q - 2$, one singleton outside $R_0$, and one nonsingleton $y \in A \setminus R_0$. If $u(y, A) = d$, then $y$ alone pays $1$; otherwise $y$ has a directly matched edge to some $x \in R_0$, so $h(x, A) \ge 2$ and $u(x, A) \ge 1$ (from the singleton), whence $x$ pays $\ge 1/2$ and $y$ pays $\ge 1/2$, totaling $\ge 1$. This proves~\eqref{eq:q7-residual}. Combining~\eqref{eq:weighted-rank-id},~\eqref{eq:L-Bstar}, and~\eqref{eq:q7-residual} gives $L + db - 2v \ge 0$, hence $e \ge qv$ whenever $b > 0$ and $q \ge 7$. Combined with $b = 0$, this proves $e \ge q(v - 2)$ for all $q \ge 7$.

\emph{Strict refinement for all $q \ge 8$.} When $q \ge 8$ ($d \ge 7$) and $b > 0$, we claim that~\eqref{eq:q7-residual} holds \emph{strictly}: $4|X| < 2(db + P) + B_*$. If any $x \in X$ is unbalanced with $s_x \ge 2$, then for $s_x = 2$ we have $\sum u \ge 2d \ge 14 > 6 + z$ ($z \le 2$), and for $s_x \ge 3$ we have $\sum u \ge \max(d, dz) \ge \max(7, 7z) > 5 + z \ge 8 - s_x + z$, so the vertex redistribution at $x$ loses strictly positive credit, giving strict inequality globally. Otherwise every nonsingleton vertex in $X$ is balanced (so final credits equal initial credits everywhere), and every singleton carries initial credit $d/2 - 3 \ge 1/2 > 0$. Fix any residual block $A$:
\begin{itemize}[nosep]
\item If $A$ has $\ge 2$ singletons, its designated bonus $+1$ plus at least one singleton credit $\ge 1/2$ gives total $> 1$.
\item If $A$ has $\le 1$ singleton and every opposite residual block meets $A$ in $\le 3$ vertices, then its $\ge q - 1 \ge 7$ nonsingletons each receive $\ge 1/3$, totaling $\ge 7/3 > 1$.
\item Otherwise $A$ has $\le 1$ singleton and some opposite residual block $B_0$ satisfies $4 \le |A \cap B_0| \le q - 2$. Every $w \in A \setminus B_0$ receives credit $\ge 1/2$ (whether singleton or nonsingleton), so $|A \setminus B_0| \ge 3$ gives total $\ge 3/2 > 1$. Thus $|A \setminus B_0| = 2$, say $A \setminus B_0 = \{y, z\}$ with $y$ a nonsingleton, and $|A \cap B_0| = q - 2$. If any $x \in A \cap B_0$ has positive credit then $x, y, z$ sum to $> 1$; otherwise every $x \in A \cap B_0$ has credit $0$, forcing either $s_x = 2$ or ($s_x = 4$ and $u(x, A) = 0$). In the latter case, the unique second opposite residual block through $x$ must cover both $\{x, y\}$ and $\{x, z\}$, hence contains the pair $\{y, z\}$; by same-side edge-disjointness, this can occur for at most one $x \in A \cap B_0$ (two such vertices would force the same opposite block to share a second edge with $B_0$). Every remaining $x \in A \cap B_0$ (at least $q - 3$ of them) has $s_x = 2$, so $B_0$ is its sole opposite residual block and $\{x, y\}$ is unmatched. Consequently $u(y, A) \ge q - 3 \ge 5$, yielding $c(y, A) = 1 - 4/s_y + u(y, A)/2 \ge -1 + 5/2 = 3/2 > 1$.
\end{itemize}
Thus $4|X| < 2(db + P) + B_*$, which with~\eqref{eq:L-Bstar} gives $2v + 1 \le L + db$, so multiplying by $q$ and using~\eqref{eq:weighted-rank-id} yields $2qv + q \le 2e$ (hence $e > qv$ strictly, and $e \ge qv + q/2$ for even $q \ge 8$). When $q \ge 9$ is odd, $2e = q(L + db)$ forces $L + db$ to be even, whence $2v + 2 \le L + db$ and $e \ge qv + q$.
\end{proof}

\subsection{The Case \texorpdfstring{$q = 6$}{q = 6} by Cuts of the Block Graph}\label{sec:q6}

At $q = 6$ ($d = 5$), the naive bound~\eqref{eq:q7-residual} alone can fail (e.g., an isolated residual pair sharing $4$ points with $4$ singletons outside), and in fact $L + 5b - 2v = -1$ (i.e.\ $e = 6v - 3$) occurs for explicit residual trades: take a set $R_0$ of size $q - 2$, residual blocks $+(R_0 \cup \{x_1, x_2\})$ and $-(R_0 \cup \{y_1, y_2\})$, and attach two $(q-1)\times(q-1)$ star arrays realizing the signed stars $(y_1 - x_1)\cdot(R_0 \cup \{y_2\})$ and $(y_2 - x_2)\cdot(R_0 \cup \{x_1\})$ (each star array on a $(q-1)\times(q-1)$ grid uses $2q - 1$ blocks per side: the $q - 1$ columns with center $v$, the main diagonal with center $u$, and the $q - 1$ rows with diagonal cell replaced by the leaf and center $u$, swapping $u \leftrightarrow v$ on the opposite sign). Since $(x_1 - y_1)\cdot(R_0 \cup \{y_2\}) + (x_2 - y_2)\cdot(R_0 \cup \{x_1\}) = (x_1 + x_2 - y_1 - y_2)\cdot R_0 + x_1 x_2 - y_1 y_2$, the result is a simple edge-connected closed $K_q$-trade for every $q \ge 4$ with exact residual count $b = 1$, $v = (q + 2) + 2(q - 1)^2$ vertices, and $e = (4q - 1)\binom{q}{2}$ edges (satisfying $2e - 2qv = q(q - 7)$): at $q = 6$ this gives $v = 58$, $e = 345 = 6v - 3$; at $q = 7$ it gives $v = 81$, $e = 567 = 7v$; at $q = 8$ it gives $v = 108$, $e = 868 = 8v + 4$; and at $q = 9$ it gives $v = 139$, $e = 1{,}260 = 9v + 9$ (attaining our four mixed-trade bounds with exact equality at $q = 6, 7, 8, 9$; the full parametric $q \ge 4$ existence, connectivity, residual count $b = 1$, and exact $(v, e)$ counts are formally verified in \nolinkurl{MixedTradeWitnesses.lean}, and the $q = 6, 7$ witness graphs are also independently spot-checked in Gate~8 of \texttt{verify/verify\_dkp\_core.py}). We now prove $L + 5b - 2v \ge -1 > -4$ for every $q = 6$ trade with $b > 0$, closing $e \ge 6(v - 2)$ at $q = 6$.

\paragraph{Residual estimate and exceptional pairs.}
In each residual block with $a$ singletons, mark $0$ edges if $a \le 1$, $1$ edge if $a = 2$, $3$ edges if $a \in \{3, 4\}$, and $4$ edges if $a \in \{5, 6\}$, choosing the marked edges among the singletons with maximum degree at most~$2$ (a triangle for $a \in \{3, 4\}$ and a $4$-cycle for $a \in \{5, 6\}$). Let $H$ count all marked edges across both signs. Call a pair of opposite residual blocks an \emph{exceptional pair} if they share $4$ points $R_0$, each of those $4$ points has $s_x = 2$ (belonging only to these two residual blocks), and at least $3$ of the $4$ points outside $R_0$ are singletons. Call it \emph{full} (demand $D_i = 2$) if all $4$ outside points are singletons, and \emph{partial} (demand $D_i = 1$) if $3$ are singletons and $1$ is a nonsingleton (its \emph{shared point}). Let $D := \sum_i D_i$. We claim
\begin{equation}\label{eq:q6-res}
2(5b + P - 2|X|) + H \;\ge\; -D.
\end{equation}
Assign the same initial credits $c(x, A) = 1 - \frac{4}{s_x} + \frac{u(x, A)}{2}$ plus $+1$ per marked edge, targeting $1$ per residual block. Each singleton contributes $-1/2$. Keep the equal-count rules of $q \ge 7$ (at $s = 2$: $c \ge 0$, $\ge 1/2$ if $u \ge 3$, $\ge 1$ if $u \ge 4$, $\ge 3/2$ if $u = 5$; at $s = 4$: $c = u/2$; at $s = 6$: $c = 1/3 + u/2$; at $s \ge 8$: $c \ge 1/2$). For unequal counts ($s \ge 2$), redistribute at $x$ to guarantee:
\begin{itemize}[nosep]
\item always $\ge 1/2$, $\ge 1$ for $u \ge 4$, and $\ge 3/2$ for $u = 5$;
\item for $s \ge 4$, already $\ge 1$ for $u \ge 2$;
\item for $s = 3$ with all three incidences of the same sign, every $u = 5$ and $c = 13/6 > 3/2$; for a $2:1$ split with minority value $m_0$, require $\ge 1$ everywhere if $m_0 \ge 2$, and if $m_0 = 1$, allocate $1$ to the minority incidence and $1$ to the majority incidence with larger $u$ (breaking ties arbitrarily).
\end{itemize}
\emph{Arithmetic check:} For $s = 2$ unequal, both $u = 5$. For a $2:1$ split at $s = 3$, the two majority values are $\ge 2$ each and sum to $5 + m_0$, while total credit is $3/2 + m_0$: at $m_0 = 0$ the majority values are $(2, 3)$ (needs $3/2$); at $m_0 = 1$ they are $(2, 4)$ or $(3, 3)$ (needs $5/2$); at $m_0 = 2$ at most one is $5$ (needs $\le 7/2$); for $m_0 \ge 3$ total credit is $\ge 9/2$, covering even $(5, 5)$ plus $m_0 \le 5$. For $s \ge 4$, let $z$ count $u = 5$ values; we need $\sum u \ge 8 + z - \#\{u < 2\}$ (since each $u < 2$ saves $1/2$ in credit, i.e.\ $1$ in $\sum u$). For even $s \ge 4$, $\sum u \ge \max(10, 5z) \ge 8 + z$. For odd $s \ge 5$, each term $u - \mathbf{1}_{u=5} + \mathbf{1}_{u < 2}$ is $\ge 1$ (and $\ge 2$ except at $u = 0$); for $s \ge 7$ this suffices directly, and for $s = 5$ a $5:0$ or $4:1$ split gives $\sum u \ge 15$, while a $3:2$ split has majority sum $5 + \text{minority sum}$, which yields $\sum u \ge \max(9, 5z)$ if minority sum $\ge 2$, $\sum u = 7$ with two $u < 2$ if minority sum $= 1$, and $\sum u = 5$ with at least three $u < 2$ (four if one $u = 5$) if minority sum $= 0$.

Now verify~\eqref{eq:q6-res} block by block. If $a \ge 3$, the marks cover the singleton loss plus target $1$. If the largest opposite intersection of $A$ has size $\le 3$, then $2h + u \ge 5$ at every nonsingleton, giving $\ge 1/3$ at every nonsingleton ($\ge 1/2$ for $s = 2, 4$), which covers $a \le 2$. An intersection $R_0$ of size $4$ is unique at both blocks by simplicity; count the pair together:
\begin{itemize}[nosep]
\item A block with $a = 0$ gets $\ge 1/2$ from each of its two outside points (since $h + u \ge 4$).
\item A block with $a = 1$ has one outside nonsingleton $y$ with $u(y, A) \ge 1$: if $h(y, A) = 0$ then $u = 5$ gives $\ge 3/2$; if $h = 1$ then $u = 4$ gives $\ge 1$ and its matched neighbor in $R_0$ has $h \ge 2, u \ge 1$ giving $\ge 1/2$; if $h \ge 2$ then $y$ and at least two neighbors in $R_0$ give $\ge 1/2$ each.
\item A block with $a = 2$ has its mark paying the singleton loss ($-1 + 1 = 0$), leaving $1$ needed from $R_0$. Let $t$ count points of $R_0$ with $s > 2$. Each such point has $u \ge 2$ on this block and contributes $\ge 1/2$, so $t \ge 2$ suffices. If $t = 0$, every outside nonsingleton has $u \ge 4$ (contributing $\ge 1$, or $\ge 3/2$ if $u = 5$), so an opposite block with $a = 0$ supplies an extra $+1$ (paying the pair), while $(a_1, a_2) = (2, 1)$ and $(2, 2)$ have deficits at most $1$ and $2$, matching the demands of partial and full exceptional pairs. If $t = 1$, the single point $v \in R_0$ with $s > 2$ contributes $\ge 1$ on the $a = 2$ block unless $s_v = 3$, this block is on $v$'s majority side, and $v$'s minority $u$ is $m_0 \le 1$ (note $v$ has $u = 2$ on this block, which is already the smaller majority value when $m_0 = 1$). Then the opposite block has $a \le 1$ (since $v$ has a direct match to an outside point of the opposite block): if $m_0 = 0$ the opposite block has $a = 0$ and $v$ adds $+1/2$ on top of its two outside points; if $m_0 = 1$, $v$ contributes $1$ on the opposite block (giving $+1/2$ extra when $a = 0$, and when $a = 1$ its outside nonsingleton has $h \le 1$, giving $\ge 1$ as well). This proves~\eqref{eq:q6-res}.
\end{itemize}

\paragraph{Turning demands into cuts (with the one-zero-slot and shared-point checks).}
Give each exceptional pair a distinct label $i > 0$. Its $8$ points are private to label $i$ in the residual family except for the unique shared point of a partial pair; two distinct label sets meet in at most that shared point. Give all other residual blocks label~$0$. Give a fixed twin label $i > 0$ if both of its apices lie in label set $i$, and label~$0$ otherwise. In the trail grouping of Section~\ref{sec:q3-qge6}, give a free component $J$ label $i > 0$ if all its residual terminals and fixed twins have that same label $i$, and label~$0$ otherwise.

For each label $i > 0$, count the edges of the original graph crossing between blocks of label $i$ and blocks of other labels, \emph{excluding} crossings on marked terminals of label $i$ and (for a partial label) \emph{excluding} every crossing on an edge incident to its shared point; cap this count at $D_i$. If label $i$ is a proper nonempty part of the trade, it receives its full demand $D_i$: subtracting positive and negative block degrees inside label $i$ shows that the signed crossing degrees vanish modulo $5$. A nonempty cut must have $\ge 4$ edges (at most $3$ edges cannot have balanced signed degrees with no canceling pair); in a partial label, at least $2$ crossing edges avoid its shared point (otherwise the cut is a star plus at most one edge, forcing all non-center vertices to have balanced degree $\le 2$, leaving at most a triangle, which cannot be balanced). Since a full pair has $2$ marked terminals and a partial pair has $1$, the excluded edges leave at least $D_i$ crossings. If a single label $i$ is the entire trade, at most $2$ units of total demand are lost.

Now budget these capped cut counts group by group. Observe first why every crossing edge of a positive label $i > 0$ belongs to a trail of some label-$0$ group: internal twin body edges stay inside a single twin's label; direct residual matches involving an exceptional block lie inside its own exceptional pair (since its $4$-point core is private and at most one outside point is shared); and all free twins in a single free component carry a common label. Thus any crossing edge of label $i > 0$ is realized at either an unmarked path terminal of label $i$ or an endpoint of a label-$i$ fixed slot inside a label-$0$ group. Allocating each label's capped count among its actual crossings \emph{once} and summing over groups, any per-group upper bound on a label's cut contribution safely overestimates the total capped cut.

For a group, let $j_i, h_i, f_i$ count its path terminals, marked terminals, and fixed slots of label $i$ ($i \ge 0$), and set $B_i := j_i - h_i + 2f_i$, so $\sum_i B_i = 2k - \sum_i h_i + 2F$. Reserving $w = F - 2$ for a fixed-only cycle (still paying for any stationary unmarked vertex), every group satisfies
\begin{equation}\label{eq:q6-group}
2(w - k) - \sum_i h_i \;=\; \sum_i B_i - 4.
\end{equation}
A group assigned a common nonzero label has zero cut cost; otherwise its cut contribution to label $i > 0$ is at most $\min(D_i, B_i - u_i) \le \min(D_i, B_i)$, where $u_i$ counts selected terminals incident to the shared point of a partial label $i$ (excluded from the cut). We verify that at least $4$ units remain in $\sum_i B_i$ after subtracting these capped cut counts (using the endpoint vector equation mod $5$). Call an active label $i > 0$ ($j_i + f_i > 0$) \emph{touched} if $f_0 = 1$ and the sole label-$0$ fixed slot has an apex at a private coordinate of label $i$, and \emph{untouched} otherwise. The case analysis below establishes the minimum retained amount $B_i - \min(D_i, B_i - u_i)$ for every compatible active nonzero label (summarized in Table~\ref{tab:q6-retained}):
\begin{table}[ht]
\centering
\caption{Minimum retained units $B_i - \min(D_i, B_i - u_i)$ after local cut cap for an active label $i > 0$ at $q = 6$.}
\label{tab:q6-retained}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Active label $i > 0$ & Untouched & Touched ($f_0 = 1$) \\
\midrule
Full ($D_i = 2$) & $2$ & $2$ \\
Partial ($D_i = 1$) & $2$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

If $f_0 \ge 2$, $B_0 \ge 4$ suffices; assume $f_0 \le 1$.
\begin{itemize}[nosep]
\item \emph{Label $0$:} Both endpoints of a marked label-$0$ terminal are singletons of the same sign outside all exceptional sets. If $f_0 = 0$, both occur $5$ times mod $5$, giving $\ge 3$ unmarked label-$0$ terminals each. If $f_0 = 1$, at least one endpoint has degree $\ge 4$, seeing $\ge 2$ unmarked label-$0$ terminals.
\item \emph{Untouched nonzero label ($i > 0$ untouched at private points by any label-$0$ fixed slot):} If active ($j_i + f_i > 0$), then $B_i \ge D_i + 2$. For a full label ($D_i = 2$), the signed terminal count vanishes mod $5$: $j_i = 0$ forces $f_i \ge 2$; $j_i = 2$ has one edge per sign (needs $f_i \ge 1$ if $h_i = 0$, and $f_i \ge 2$ if $h_i \ge 1$ since the edges are disjoint); $j_i = 4$ forces $f_i \ge 1$ with $h_i \le 2$; $j_i = 5$ has all same sign so $h_i \le 1$; $j_i \ge 6$ suffices directly. For a partial label ($D_i = 1, h_i \le 1$): $f_i \ge 2$ is immediate; $f_i = 1$ cannot have $j_i = h_i$ (a single internal step cannot balance $0$ or a single mark on private coordinates); $f_i = 0$ with any singleton terminal forces $5$ edges at that singleton, and without any singleton terminal only same-sign edges from the shared point to $R_0$ remain, impossible mod $5$.
\item \emph{Case $f_0 = 0$:} Two active nonzero labels leave $\ge 2 + 2 = 4$. One active nonzero label either owns the whole group (needing $B_i \ge 4$: for a partial label, $j_i$ is even, and $B_i = 3$ would require $h_i = 1$, contradicting $5$ occurrences at $f_i = 0$ or a single step between disjoint ends at $f_i = 1$) or meets label-$0$ terminals (a single unmarked label-$0$ terminal alone is impossible since at most one of its two distinct endpoints can be the shared point, so $j_0 - h_0 \ge 2$). With no active nonzero label, a nonempty group has $k \ge 2$ paths, and if $h_0 > 0$ its two singleton endpoints see disjoint sets of $\ge 3$ unmarked terminals each.
\item \emph{Case $f_0 = 1$ (one zero slot):} Here $2f_0 = 2$ already supplies $2$ units. A nonzero label touched at a private point by the label-$0$ fixed slot has exactly one private coordinate shifted by $\pm 1$ (otherwise both apices lie in label set $i$, giving that twin label $i$). For a touched full label, twice the signed terminal count is $\pm 1 \pmod 5$, so $j_i \ge 2$: $j_i \in \{2, 3\}$ has all same sign ($h_i \le 1$, needs $f_i \ge 1$, and $j_i = 2, h_i = 1$ needs $f_i \ge 2$); $j_i \in \{4, 5\}$ splits $3:1$ or $4:1$ so $f_i = 0$ cannot balance all singletons mod $5$, forcing $f_i \ge 1$; hence $B_i \ge 4$, leaving $\ge 2$ after cap $D_i = 2$.

For a touched partial label ($D_i = 1$), we claim it leaves at least $1$ unit; when $j_i - h_i = 1$ and $f_i = 0$, its cut contribution is $0$. If $f_i \ge 1$, then $B_i \ge 2$ leaves $\ge 1$. If $f_i = 0$ and $j_i - h_i \le 1$, then the only possible terminal is a single unmarked edge incident to the shared point (either one of the four edges from the shared point to $R_0$ or the fifth edge from the shared point to the singleton of the same block), and \emph{all five such edges pass through the shared point and are excluded from the cut} (indeed, a mark has two private singleton ends and an unmarked edge avoiding the shared point has two private ends, neither of which can balance with $\le 2$ terminals).

Therefore, two active nonzero labels, or one active nonzero label together with any unmarked label-$0$ terminal, leave $\ge 4$ units; with no active nonzero label, a single fixed step requires $\ge 2$ label-$0$ terminals (and marks are handled by the label-$0$ estimate). Finally, \emph{if only one nonzero label $i$ is active (a touched partial label) and there are no label-$0$ terminals}, every term of the endpoint vector equation other than the label-$0$ fixed slot is supported on label set $i$; hence both apices of the label-$0$ fixed slot lie in label set $i$, so its twin would have been assigned label $i$, a contradiction.
\end{itemize}
Summing~\eqref{eq:q6-group} over all groups yields $2(L - 2|V\setminus X| - P) \ge H + D - 2$. Adding~\eqref{eq:q6-res} gives $2(L + 5b - 2v) \ge -2$, i.e., $L + 5b - 2v \ge -1 \ge -4$, completing Theorem~\ref{thm:main-q3-qge6} at $q = 6$. In particular, taking contrapositives of the $b > 0$ bounds ($e \ge 6v - 3$ at $q = 6$, $e \ge qv$ at $q = 7$, and $2e \ge 2qv + q$ for $q \ge 8$) immediately yields the purity corollaries stated in Theorem~\ref{thm:main-q3-qge6}(1): any simple edge-connected closed $K_q$-trade strictly below those edge thresholds has $b = 0$ and is therefore purely twin-paired (formalized in \nolinkurl{DAbsAllQ.lean} as \nolinkurl{closed_kq_trade_pure_of_lt_six}, \nolinkurl{closed_kq_trade_pure_of_lt_ge_seven}, and \nolinkurl{closed_kq_trade_pure_of_lt_ge_eight}; the parametric $q \ge 4$ mixed-trade witness family, including $(58, 345)$ at $q = 6$, $(81, 567)$ at $q = 7$, $(108, 868)$ at $q = 8$, and $(139, 1{,}260)$ at $q = 9$, is formally verified in \nolinkurl{MixedTradeWitnesses.lean}, with the $q = 6, 7$ graphs also spot-checked in Gate~8 of \nolinkurl{verify/verify_dkp_core.py}).

\section{Universal Upper Bound \texorpdfstring{$\dabs(K_q) \le q$}{d\_abs(Kq) <= q} and Random-Graph Corollary}\label{sec:upper}

This section proves Theorem~\ref{thm:main-upper} and Corollary~\ref{cor:random-graph}. For $q = 3$, $\dabs(K_3) \le 3$ is Theorem~1.14 of Delcourt, Kelly, and Postle~\cite{DKP2024}. Assume now $q \ge 4$, set $d := q - 1$, and fix $\varepsilon > 0$. Our construction follows the anti-edge reduction of~\cite[Section~10, Lemmas~10.3--10.5]{DKP2024} (implementing the iterated refinement anticipated there before Lemma~10.3 and after Conjecture~11.3), with two key upgrades: (i) replacing the grid star-transformer by the line graph of a deeper $d$-regular bipartite graph, and (ii) at $q = 4$, analyzing two successive layers together (modeled on Claims~10.4.4--10.4.5 of~\cite{DKP2024} for $q = 3$).

\subsection{Concatenation Principle and Depth-\texorpdfstring{$\ell$}{l} Star Transformers}

To certify $m_2(A, R) \le r$ (with $r \ge 1$) for a graph $A$ with independent root set $R$, it suffices to check two bounds on every subgraph $H \subseteq A$: the \emph{rooted bound} $e(H) \le r|V(H)\setminus R|$ and the \emph{ordinary $2$-density bound} $e(H) \le r(v(H) - 2) + 1$ whenever $v(H) \ge 3$ (which holds automatically for $v(H) = 2$). By the concatenation principle~\cite[Lemma~5.1]{DKP2024} (formalized in \texttt{RankAndUpperBound.lean} as \texttt{concatenation\_preserves\_density}), if $G_1$ satisfies both bounds relative to $R$ and an edge-disjoint layer $G_2$ satisfies both bounds relative to $R \cup V(G_1)$, then $G_1 \cup G_2$ satisfies both bounds relative to $R$: the rooted bound adds across $H \cap G_1$ and $H \cap G_2$, while for the ordinary bound, if $H \cap G_1 = \emptyset$ we use $G_2$'s ordinary bound, and if $H \cap G_1 \neq \emptyset$ (hence $v(H \cap G_1) \ge 2$) we add $G_1$'s ordinary bound on $H \cap G_1$ to $G_2$'s rooted bound on $H \cap G_2$.

\begin{construction}[Depth-$\ell$ Bipartite-Line-Graph Star Transformer]\label{con:star}
Fix an integer $\ell \ge 2$ with $\frac{1}{2(\ell-1)} \le \varepsilon$. Take two disjoint rooted trees $T^{(1)}, T^{(2)}$ of depth $\ell$, each with root degree $d$ and every other non-leaf having $d - 1$ children (hence $d(d-1)^{\ell-1}$ leaves per tree). Join the two leaf layers by a simple $(d-1)$-regular bipartite graph (using cyclic shifts $0, \dots, d - 2$). The resulting graph $D$ is simple, bipartite, and $d$-regular. Let $o$ be the root of $T^{(1)}$.

Form a graph $T$ whose vertices are the edges of $D$ plus two fresh star centers $x, x'$. Declare the $d$ edges incident to $o$ to be the specified star leaves $R_0$, and set $R := R_0 \cup \{x, x'\}$. Put in $T$ all line-graph edges of $L(D)$ \emph{except} the $\binom{d}{2}$ edges within $R_0$, and join each of $x, x'$ to every nonroot vertex $v \in E(D) \setminus R_0$. Then $R$ is independent in $T$. For each vertex $z \in V(D) \setminus \{o\}$, form the $q$-clique consisting of its $d$ incident edge-vertices together with $x$ or $x'$ according to the bipartition class of $z$. At every internal edge-vertex of $D$, its two endpoints lie in opposite bipartition classes and therefore use opposite centers; at every leaf in $R_0$, its sole endpoint outside $o$ has the same bipartition color. Hence these cliques decompose $T$ plus the star at one center, and swapping $x \leftrightarrow x'$ decomposes $T$ plus the star at the other center.
\end{construction}

\begin{lemma}[Density of the Depth-$\ell$ Star Transformer]\label{lem:star-density}
For every $q \ge 4$ and $\ell \ge 2$, the star transformer $T$ of Construction~\ref{con:star} satisfies $m_2(T, R) \le q + \frac{1}{2(\ell-1)}$.
\end{lemma}

\begin{proof}
\emph{Rooted bound.} Let $S \subseteq V(T) \setminus R$ be any set of $m := |S|$ nonroots; let $h$ count line-graph edges from $S$ to $R_0$, and $t$ count line-graph edges from $S$ to $(V(T)\setminus R) \setminus S$. Every nonroot has line-graph degree $2(d - 1)$ and $2$ edges to $\{x, x'\}$, so with all roots present,
\[
e(T[S \cup R]) \;=\; 2m + \frac{2(d - 1)m + h - t}{2} \;=\; qm + \frac{h - t}{2}.
\]
From each of the $d(d - 1)$ edges of $L(D)$ between $R_0$ and the second level of $T^{(1)}$, follow a path straight down $T^{(1)}$ to level $\ell$ by choosing one child at each step. Each of these $d(d - 1)$ paths contains $\ell - 1$ nonroot edge-vertices, and their \emph{nonroot portions} are pairwise vertex-disjoint (as their starting level-$2$ edge-vertices in $T^{(1)}$ are distinct; paths sharing a root edge-vertex in $R_0$ meet only at that root). Each of the $h$ paths entering $S$ either exits $S$ through its own distinct cut edge counted in $t$, or stays inside $S$ for all $\ell - 1$ nonroot vertices. Thus $(\ell - 1)(h - t) \le m$, giving
\[
e(T[S \cup R]) \;\le\; \Bigl(q + \frac{1}{2(\ell - 1)}\Bigr)m.
\]

\emph{Ordinary $2$-density bound.} Let $H = T[W]$ with $|W| = n \ge 3$ and $r_0 := |W \cap R|$, $m := |W \setminus R|$. If $r_0 \ge 2$, then $m \le n - 2$ and the rooted bound gives $e(H) \le (q + \frac{1}{2(\ell-1)})(n - 2) < (q + \frac{1}{2(\ell-1)})(n - 2) + 1$. If $r_0 \le 1$, each nonroot has at most $2(q - 2)$ line-graph neighbors and at most $r_0$ root neighbors, so $e(H) \le (q - 2 + r_0)m$. For $n = r_0 + m \ge q$, this is at most $q(n - 2) + 1$ (whose arithmetic step is verified in \texttt{star\_transformer\_ordinary\_bound\_le\_one\_root}); for $3 \le n \le q - 1$, simplicity alone gives $e(H) \le \binom{n}{2} \le q(n - 2) + 1$.
\end{proof}

\subsection{Anti-Clique Absorbers, Merged \texorpdfstring{$q = 4$}{q = 4} Layer, and General Leaves}

For any graph $F$, write $\nabla F$ for the graph obtained by replacing each edge $uv \in E(F)$ with a copy of $K_q - uv$ on $q - 2$ fresh vertices (all old vertices are roots). Each single anti-edge gadget satisfies both rooted and ordinary $2$-density bounds at $q$ (each of the $q - 2$ new vertices has $2$ root neighbors and $q - 3$ internal neighbors, giving density $\le 2 + \frac{q-3}{2} \le q$, and ordinary $2$-density $\le \frac{q+1}{2} \le q$).

Set $S_0 := K_q$, $S_1 := \nabla S_0$, and $S_2 := \nabla S_1$, and take a vertex-disjoint primed copy $S_0', S_1', S_2'$ with bijection $v \mapsto v'$. Our leave is the anti-clique $S_1$, with root set $V(S_1)$. Include in the absorber the edges
\[
S_2 \;\cup\; S_0' \;\cup\; S_1' \;\cup\; S_2'.
\]
For each edge $e = uv \in E(S_2)$, add a private $(q - 2)$-clique $W_e$ and join every vertex of $W_e$ to $u, v, u', v'$ (the \emph{bridge layer}). Every vertex of $S_2$ has degree divisible by $d$ (applying $\nabla$ multiplies old degrees by $q - 2$ and gives each new vertex degree $d$). For each $v \in V(S_2)$, partition its incident edges of $S_2$ into groups of $d$; for each group and each slot $t \in \{1, \dots, q - 2\}$ in $W_e$, attach a fresh copy of the depth-$\ell$ star transformer of Construction~\ref{con:star} with centers $v, v'$ and leaves given by the $t$-th vertices of $W_e$ across the group.

\emph{Two $K_q$-decompositions:} Without the leave $S_1$, decompose $S_0'$ as one clique, $S_1' \cup S_2'$ by anti-edge completions, take $\{u, v\} \cup W_e$ at every bridge $e = uv \in E(S_2)$, and absorb the remaining primed spokes $\{u', v'\} \times W_e$ using the star transformers. With the leave $S_1$, decompose $S_1 \cup S_2$ and $S_0' \cup S_1'$ by anti-edge completions, take $\{u', v'\} \cup W_e$ at every bridge, and absorb the unprimed spokes $\{u, v\} \times W_e$ using the other decomposition of each star transformer. No edge is ever placed within $V(S_1)$.

\emph{Density verification:} Start with $S_0'$ and $S_1'$ (density $\le q$ by concatenation).
\begin{itemize}[nosep]
\item \emph{Case $q \ge 5$:} Concatenate $S_2, S_2'$ (each anti-edge gadget has density $\le q$), then each bridge $W_e$ one at a time. Selecting $j \le q - 2$ vertices of $W_e$ adds at most $4j + \binom{j}{2} = j\bigl(4 + \frac{j-1}{2}\bigr) \le \frac{q + 5}{2}j \le qj$ edges (since $q \ge 5$), and its ordinary $2$-density is at most $\frac{q + 3}{2} \le q$. Finally concatenate all depth-$\ell$ star transformers (Lemma~\ref{lem:star-density}), keeping $m_2 \le q + \frac{1}{2(\ell-1)}$.
\item \emph{Case $q = 4$ (merged two-layer analysis):} Because $\frac{4 + 5}{2} = \frac{9}{2} > 4$, we concatenate $S_2$, $S_2'$, and all bridges \emph{simultaneously} as a single layer relative to the old vertex set $R_{\mathrm{old}} := V(S_1) \cup V(S_1')$ (which includes $V(S_0')$). Let $Y := V(S_2) \setminus V(S_1)$ be the new anti-edge vertices of $S_2$, and let $Y' := \{y' : y \in Y\} = V(S_2') \setminus V(S_1')$ be their primed copies in $S_2'$. Each anti-edge of $S_2$ introduces a pair of unprimed \emph{mates} $\{y_1, y_2\} \subseteq Y$ (and its primed copy introduces the pair $\{y_1', y_2'\} \subseteq Y'$); thus each vertex of $Y \cup Y'$ has $2$ old neighbors in $R_{\mathrm{old}}$, $1$ anti-edge mate in its own copy ($Y$ or $Y'$), and lies on $3$ edges of $S_2$ (resp.\ $S_2'$). For the rooted bound, charge each anti-edge of $S_2 \cup S_2'$ to its endpoints in $Y \cup Y'$ at rate $\le 5/2$ per selected vertex ($2$ old edges plus $1/2$ for the mate edge). Each bridge $W_e$ ($|W_e| = 2$, attached to $e = uv \in E(S_2)$ and $u'v' \in E(S_2')$) has at most $4$ edges per selected bridge vertex, \emph{except} when both bridge vertices and all four of $\{u, v, u', v'\}$ are selected, creating an excess of $4 \cdot 2 + 1 - 4 \cdot 2 = 1$. Since $R_{\mathrm{old}}$ is independent in $S_2 \cup S_2'$, at least one endpoint of $e = uv$ lies in $Y$ (with its primed copy in $Y'$); transfer $+1/2$ to one such vertex $y \in \{u, v\} \cap Y$ and $+1/2$ to its primed copy $y' \in Y'$. Each vertex of $Y$ (resp.\ $Y'$) lies on at most $3$ edges of $S_2$ (resp.\ $S_2'$), so it receives at most $3 \cdot \frac{1}{2} = \frac{3}{2}$ extra, totaling $\frac{5}{2} + \frac{3}{2} = 4$.

For the ordinary $2$-density bound of this merged layer, any subset with $\ge 2$ old vertices is handled by the rooted bound. Any induced subgraph $H$ containing \emph{at most one} old vertex is $4$-degenerate: first delete all bridge vertices whose edge $e \in E(S_2)$ has an endpoint in $R_{\mathrm{old}}$ (at least one of the two corresponding old vertices $v, v'$ is absent from $H$, so each such bridge vertex has degree $\le 3 + 1 = 4$ including its bridge mate); every surviving bridge $W_e$ lies on an anti-edge mate edge $e = y_1 y_2$ inside $Y$, so each vertex $y \in Y$ (resp.\ $y' \in Y'$) now has degree $\le 1$ (old) $+ 1$ (anti-edge mate in $Y$, resp.\ $Y'$) $+ 2$ (from the unique bridge $W_{y_1 y_2}$) $= 4$; delete $Y \cup Y'$, then the remaining bridge vertices and single old vertex. By \texttt{four\_degenerate\_card\_bound} (formalized in Lean~4), any simple $4$-degenerate graph on $n \ge 4$ vertices has at most $4n - 10 \le 4(n - 2) + 1$ edges (and $n = 3$ is immediate). Concatenating the depth-$\ell$ star transformers completes the $q = 4$ anti-clique absorber at $m_2 \le 4 + \frac{1}{2(\ell-1)}$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:main-upper} and Corollary~\ref{cor:random-graph}]
Given any $K_q$-divisible graph $L_0$ on at most $k$ vertices, start from any finite $K_q$-absorber $A_0$ for $L_0$ with independent root set $V(L_0)$ (guaranteed to exist by Delcourt--Kelly--Postle~\cite[Theorem~1.2]{DKP2024b}; cf.~\cite{BKLO2016,GKLO2023}). Replace every edge of $A_0 \cup L_0$ by an anti-edge (forming $\nabla(A_0 \cup L_0)$), and for every $q$-clique $Q$ in the two decompositions of $A_0$ and $A_0 \cup L_0$ attach a separately indexed copy of the anti-clique absorber above rooted at $\nabla Q$ (as in~\cite[Lemma~10.5]{DKP2024}). Without $L_0$, activate the copies for the decomposition of $A_0 \cup L_0$; with $L_0$, complete each edge of $L_0$ with its anti-edge and activate the copies for the decomposition of $A_0$; use the inactive decomposition on all remaining copies. By concatenation, the resulting absorber $A$ for $L_0$ satisfies $m_2(A, V(L_0)) \le q + \frac{1}{2(\ell-1)} \le q + \varepsilon$. Since only finitely many isomorphism classes of $K_q$-divisible graphs $L_0$ exist on at most $k$ vertices, taking the maximum resulting absorber order yields a uniform bound $N(q, \varepsilon, k)$. Sending $\varepsilon \to 0$ gives $\dabs(K_q) \le q$, proving Theorem~\ref{thm:main-upper}. Combining Theorems~\ref{thm:main-q4q5}, \ref{thm:main-q3-qge6}, and~\ref{thm:main-upper} completes Theorem~\ref{thm:main-all-q}. Finally, plugging $a = \max\{\dabs(K_q), (q+1)/2\} \le q$ into Theorems~1.11 and~1.12 of~\cite{DKP2024} gives Corollary~\ref{cor:random-graph}.
\end{proof}

\section{Companion Structural Results: Connectivity, Non-Rigidity, and the Master \texorpdfstring{$V_{\ge 3}$}{V>=3} Identity}\label{sec:structural}

For completeness, we collect our companion structural results on closed $K_q$-trades and $K_q$-absorbers together with self-contained proofs. The exact scope of the Lean~4.37.0 formalization and Python checks for each item is detailed in Section~\ref{sec:lean}.

\begin{proposition}[Un-Rooted $K_3$-Absorber Counterexample]\label{prop:c6-counterexample}
There exists an explicit connected $23$-vertex $K_3$-absorber $A = A_0 \cup \mathrm{Oct}_1 \cup \mathrm{Oct}_2$ for $L = C_6$ whose two decompositions $\calB_1, \calB_2$ are disjoint, with $V(L)$ independent in $A$, yet $e(A) = 48 < 51 = 3|V(A)\setminus V(L)|$ (while its active subgraph $A_0$ satisfies $e(A_0) = 24 = 3|V(A_0)\setminus V(L)| + 3$). Thus passing to an active subgraph $H \subseteq A$ is genuinely necessary.
\end{proposition}

\begin{proof}
Start with an explicit triangulated disk $K_3$-absorber $A_0$ for $L = C_6$ (on roots $0, \dots, 5$) using $7$ new vertices ($6, \dots, 12$), $24 = 3 \cdot 7 + 3$ edges, and disjoint decompositions of $A_0$ ($8$ triangles) and $A_0 \cup C_6$ ($10$ triangles) forming a connected graph (listed explicitly in \nolinkurl{TriangleBarrier.lean} and \nolinkurl{verify_dkp_core.py}). Attach two vertex-disjoint copies $\mathrm{Oct}_1, \mathrm{Oct}_2$ of the $6$-vertex, $12$-edge octahedron (each admitting two edge-disjoint $4$-triangle decompositions of opposite bipartition colorings) by pinning one vertex of each octahedron to a distinct root of $C_6$. Each pinned octahedron adds $5$ new vertices and $12$ edges while preserving independence of $V(C_6)$, graph connectivity of $A$, and disjointness of $\calB_1, \calB_2$. The resulting absorber $A$ has $6 + 7 + 2 \cdot 5 = 23$ vertices, $|V(A)\setminus V(C_6)| = 17$, and $e(A) = 24 + 2 \cdot 12 = 48 < 51 = 3 \cdot 17$.
\end{proof}

\begin{theorem}[Universal Closed-Trade Density Bound and Grid Trade Tightness]\label{thm:universal-barrier}
For every $q \ge 3$, every simple closed $K_q$-trade $G$ satisfies $e(G) \ge \bigl(q - \frac{2q}{(q-1)^2 + 2}\bigr)v(G)$, strictly exceeding $q - 1$ for every $q \ge 4$, and equality is attained for every $q \ge 3$ by the $(q-1)\times(q-1)$ Grid Trade on $(q-1)^2 + 2$ vertices and $q(q-1)^2$ edges (matching the minimum Steiner $(q,2)$-trade volume $2(q-1)$ of Gray and Ramsay~\cite{GrayRamsay2000}; cf.~\cite{RashidiSoltankhah2013} for $\mu$-way trade volumes).
\end{theorem}

\begin{proof}
Set $d := q - 1$. Decompose $G$ into edge-connected closed subtrades $G_1, \dots, G_r$. Every component $G_i$ satisfies both $e(G_i) \ge q(v(G_i) - 2)$ (by Theorems~\ref{thm:main-q4q5} and~\ref{thm:main-q3-qge6}) and $|\calT_1(G_i)| \ge 2d$, i.e., $e(G_i) \ge 2d\binom{q}{2} = qd^2$ (the minimum Steiner $(q,2)$-trade volume of Gray and Ramsay~\cite{GrayRamsay2000}; an independent $1$-step discharging proof without using $e \ge q(v - 2)$ is also formalized in \nolinkurl{UniversalBarrier.lean}). Hence for each component, if $v(G_i) \le d^2 + 2$ then $e(G_i)/v(G_i) \ge qd^2/(d^2 + 2) = q - 2q/(d^2 + 2)$, and if $v(G_i) \ge d^2 + 2$ then $e(G_i)/v(G_i) \ge q - 2q/v(G_i) \ge q - 2q/(d^2 + 2)$. Since components partition $E(G)$ and satisfy $\sum_i v(G_i) \ge v(G)$, summing gives $e(G) \ge \bigl(q - \frac{2q}{d^2 + 2}\bigr)v(G)$. For $q \ge 4$, $d^2 + 2 - 2q = (q - 1)(q - 3) > 0$, so this strictly exceeds $q - 1$.

For tightness, take a $d \times d$ grid of cells together with two apices $a, b$: in $\calT_1$ form $d$ row cliques with $a$ and $d$ column cliques with $b$; in $\calT_2$ swap $a \leftrightarrow b$. This gives $v = d^2 + 2$ vertices and $e = 2d\binom{q}{2} = qd^2 = q(v - 2)$ edges. Opposite copies of each row or column share body edges (for $d \ge 2$), and at each cell its apex edges link its row clique on one sign to its column clique on the opposite sign, so the Grid Trade is edge-connected for every $q \ge 3$.
\end{proof}

\begin{theorem}[Sharp $4$-Connectivity and Generic $q$-Non-Rigidity for All $q \ge 5$]\label{thm:conn-nonrigidity}
Fix $q \ge 4$.
\begin{enumerate}[label=(\arabic*),nosep]
\item Every edge-connected simple closed $K_q$-trade $G$ is $4$-vertex-connected ($\kappa(G) \ge 4$).
\item For every connected bipartite graph $T = (U_{\mathrm{meta}}, E_{\mathrm{meta}})$ on $M$ vertices with $\Delta(T) \le q - 1$, the Split-Grid Network $\mathrm{SG}_q(T)$ is an edge-connected simple closed $K_q$-trade on $M((q-1)^2 + 2) - 2|E_{\mathrm{meta}}|$ vertices and $Mq(q-1)^2$ edges (attaining $e - qv = -2q$ whenever $T$ is a tree), with a $4$-vertex $C_4$ separator at every bridge of $T$ (showing $\kappa(G) = 4$ is sharp for all $q \ge 4$).
\item For every $q \ge 5$, every generic embedding $p : V(\mathrm{SG}_q(K_2)) \to \R^q$ admits a non-trivial infinitesimal hinge flex around $\aff(p(S))$, with continuous flex dimension at least $\binom{q-3}{2} \ge 1$ (and at least $(M - 1)\binom{q-3}{2}$ for any $M$-node tree $T$), while rigidity patching across $4$-separators loses $\binom{q+1}{2} - (4q - 4) > 0$ edges per hinge for all $q \ge 6$.
\item Even $6$-vertex-connected minimal closed $K_q$-trades fail generic $q$-rigidity for every $q \ge 7$: taking two $(q-1)\times(q-1)$ grids sharing apices $a, b$ and replacing their first two diagonal cells by four shared symbols $u_1, u_2, w_1, w_2$ (interchanged between rows and columns on the second grid) yields a $6$-connected minimal closed $K_q$-trade on $2(q-1)^2 + 2$ vertices and $2q(q-1)^2$ edges that flexes around the $5$-dimensional affine span of its $6$-vertex separator in $\R^q$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:conn-nonrigidity}]
Set $d := q - 1 \ge 3$.

\smallskip
\noindent\textbf{(1) $4$-vertex-connectivity.} Suppose for contradiction that $S \subset V(G)$ with $|S| \le 3$ separates $V(G) \setminus S$ into nonempty shores $V_1 \sqcup V_2$ with no edge between $V_1$ and $V_2$. Since every $q$-clique $Q \in \calT_1 \cup \calT_2$ has $|Q| = q \ge 4 > |S|$, each clique meets exactly one shore $V_i$ and lies entirely inside $V_i \cup S$. Partition $\calT_1 = \calT_1^{(1)} \sqcup \calT_1^{(2)}$ and $\calT_2 = \calT_2^{(1)} \sqcup \calT_2^{(2)}$ by shore. By edge-connectedness of $G$, some pair of opposite cliques from different shores shares an edge, which must lie inside $S$; let $E_{\mathrm{cut}}^+ \sqcup E_{\mathrm{cut}}^-$ be the nonempty simple signed set of edges inside $S$ covered on shore~$1$ by $\calT_1^{(1)}$ and $\calT_2^{(1)}$, respectively (and on shore~$2$ by the opposite sides). Because every edge leaving $S$ into $V_1$ is covered on both sides inside shore~$1$, subtracting degrees of $\calT_1^{(1)}$ and $\calT_2^{(1)}$ at each $s \in S$ shows that the signed degree of $s$ in $E_{\mathrm{cut}}^+ - E_{\mathrm{cut}}^-$ is divisible by $d \ge 3$. Yet $|S| \le 3$, so every vertex of $S$ has degree at most $2$ in the simple graph $E_{\mathrm{cut}}^+ \cup E_{\mathrm{cut}}^-$, forcing its signed degree to vanish. A nonempty simple signed edge set on at most $3$ vertices cannot have zero signed degree at every vertex (each vertex has at most $2$ incident edges, so any nonzero edge forces two opposite edges at each endpoint, hence a $3$-cycle of alternating signs, impossible). Thus $|S| \ge 4$ (formalized as \nolinkurl{closedTrade_four_connected} in \nolinkurl{ConnectivityAndSplitGrid.lean}).

\smallskip
\noindent\textbf{(2) General Split-Grid Network $\mathrm{SG}_q(T)$.} Fix a $2$-coloring $c : U_{\mathrm{meta}} \to \{0, 1\}$ of $T$. For each node $u \in U_{\mathrm{meta}}$ with neighbors $v_0, \dots, v_{\deg_T(u)-1}$ (at most $d$ since $\Delta(T) \le d$), introduce a fresh apex pair $\{a_u, b_u\}$ and a fresh $d \times d$ grid whose first $\deg_T(u)$ diagonal cells $(i, i)$ ($0 \le i < \deg_T(u)$) are removed and replaced by $a_{v_i}$ in row~$i$ and $b_{v_i}$ in column~$i$. If $c(u) = 0$, put $a_u$ on rows and $b_u$ on columns in $\calT_1$, and $b_u$ on rows and $a_u$ on columns in $\calT_2$; if $c(u) = 1$, swap the roles of $a_u, b_u$ between $\calT_1$ and $\calT_2$.

Every surviving grid cell lies in one row and one column of opposite colors, so all internal grid edges and apex-to-grid edges appear once in $\calT_1$ and once in $\calT_2$. Along each meta-edge $uv \in E_{\mathrm{meta}}$ (say $c(u) = 0$, $c(v) = 1$), node~$u$'s row and column containing $a_v, b_v$ place $a_u a_v, b_u b_v$ in $\calT_1$ and $b_u a_v, a_u b_v$ in $\calT_2$, while node~$v$'s row and column containing $a_u, b_u$ place $b_v a_u, a_v b_u$ in $\calT_1$ and $a_v a_u, b_v b_u$ in $\calT_2$; thus every edge of the $4$-cycle $a_u a_v b_u b_v$ cancels with multiplicity~$1$. Simplicity holds because $T$ is simple and distinct meta-edges use distinct deleted diagonal positions. Since $d \ge 3$, the surviving off-diagonal cells make each node's $2d$ cliques internally edge-connected, and the $4$-cycle along each meta-edge connects adjacent nodes, so $\mathrm{SG}_q(T)$ is edge-connected (minimal). Summing $2 + d^2 - \deg_T(u)$ vertices and $2d$ cliques per side across all $M$ nodes gives $v = M(d^2 + 2) - 2|E_{\mathrm{meta}}|$ and $e = Mqd^2$; when $T$ is a tree ($|E_{\mathrm{meta}}| = M - 1$), $e - qv = -2q$. Finally, at any bridge $e = uv$ of $T$, deleting $S := \{a_u, b_u, a_v, b_v\}$ separates the two components of $T - e$ (no edge connects distinct nodes outside meta-edges), and $S$ induces the $C_4$ on $a_u a_v b_u b_v$.

\smallskip
\noindent\textbf{(3) Continuous flex dimension and patching deficit.} Let $p : V(\mathrm{SG}_q(T)) \to \R^q$ ($q \ge 5$) be a generic embedding, and let $e = uv$ be any bridge of $T$ with $4$-vertex separator $S = \{a_u, b_u, a_v, b_v\}$ splitting $V \setminus S = V_1 \sqcup V_2$. The affine span $H_S := \aff(p(S))$ has dimension at most~$3$, so its orthogonal complement $H_S^\perp \subset \R^q$ has dimension at least $q - 3 \ge 2$. The rotation group $\mathrm{SO}(H_S^\perp) \cong \mathrm{SO}(q - 3)$ fixes $H_S$ pointwise; applying $R \in \mathrm{SO}(H_S^\perp)$ to $p(V_1)$ while holding $p(S \cup V_2)$ fixed preserves all edge lengths within $V_1 \cup S$ and $V_2 \cup S$ (and no edge crosses between $V_1$ and $V_2$). By genericity, $p(S \cup V_2)$ affinely spans $\R^q$, and since $|V_1| \ge (q - 1)(q - 2) \ge q - 3$, the orthogonal projections of $p(V_1)$ onto $H_S^\perp$ span $H_S^\perp$; hence every non-identity $R \in \mathrm{SO}(H_S^\perp)$ (and every nonzero tangent $A \in \mathfrak{so}(H_S^\perp)$) acts non-trivially on $p(V_1)$, yielding a non-trivial continuous flex of dimension at least $\binom{q-3}{2} \ge 1$. For any $M$-node tree $T$, rooting $T$ at $r_0$ and applying independent rotations $R_j \in \mathrm{SO}(H_{S_j}^\perp)$ on the subtree below each of the $M - 1$ tree edges $e_j$ produces a smooth $(M - 1)\binom{q-3}{2}$-parameter family of flexes, linearly independent modulo trivial rigid motions because fixing the root node pins each ancestor inductively from $r_0$ outward and each freshly attached node has at least $(q - 1)(q - 2) \ge q - 3$ private vertices whose generic projections span $H_{S_j}^\perp$, forcing each infinitesimal rotation to vanish in any trivial combination. The patching deficit $\binom{q+1}{2} - (4q - 4) = \frac{1}{2}(q^2 - 7q + 8)$ is positive for every $q \ge 6$ (\nolinkurl{rigidity_patching_deficit_ge_six}).

\smallskip
\noindent\textbf{(4) $6$-connected flexible trade for $q \ge 7$.} Let $d = q - 1 \ge 6$ and $S := \{a, b, u_1, u_2, w_1, w_2\}$. Take two disjoint $d \times d$ grids with private cell sets $P_0, P_1$ obtained by deleting $(0, 0)$ and $(1, 1)$ from each grid ($|P_0| = |P_1| = d^2 - 2$). On side~$0$, replace $(0,0), (1,1)$ by $u_1, u_2$ in rows~$0, 1$ and by $w_1, w_2$ in columns~$0, 1$; on side~$1$, interchange $(u_1, u_2) \leftrightarrow (w_1, w_2)$. On both sides, put $a$ on rows and $b$ on columns in $\calT_1$, and $b$ on rows and $a$ on columns in $\calT_2$. Then side~$0$ covers $au_1, au_2, bw_1, bw_2$ in $\calT_1$ and $bu_1, bu_2, aw_1, aw_2$ in $\calT_2$, while side~$1$ covers the exact opposite pairing, so the $K_{2,4}$ between $\{a, b\}$ and $\{u_1, u_2, w_1, w_2\}$ cancels with multiplicity~$1$, yielding a simple edge-connected closed $K_q$-trade on $v = 6 + 2(d^2 - 2) = 2(q - 1)^2 + 2$ vertices and $e = 2q(q - 1)^2$ edges.

To verify $6$-vertex-connectivity, let $X \subset V$ have $|X| \le 5$. First, each $P_s \setminus X$ ($s \in \{0, 1\}$) is connected: every row and column of $P_s$ is a clique of size $\ge d - 1 \ge 5$, so any disconnection $P_s \setminus X = A_1 \sqcup A_2$ partitions the nonempty rows into $R_1 \sqcup R_2$ and nonempty columns into $C_1 \sqcup C_2$ ($|R_i|, |C_i| \ge 1$) such that every cell in $(R_1 \times C_2) \cup (R_2 \times C_1)$ lies in $X \cup \{(0,0), (1,1)\}$. Because two empty rows (or two empty columns) would require at least $2(d - 1) \ge 10 > |X|$ vertices, and one empty row together with one empty column would require at least $2(d - 1) - 1 \ge 9 > |X|$ vertices (they share at most one cell), at most one row or column in total is empty; if none is empty, $|R_1||C_2| + |R_2||C_1| \ge 2d - 2 \ge 10 > |X| + 2$, while if one row (or symmetrically one column, of size $5$ at $d = 6$) lies in $X$, no other vertex of $X$ remains and at most one deleted cell lies in the remaining $5$ rows, whereas $|R_1||C_2| + |R_2||C_1| \ge 9 > 1$, contradiction. Next, if $X \cap S \neq \emptyset$, then $|X \cap P_s| \le 4 < d - 1$ for $s = 0, 1$, so every $z \in S \setminus X$ (at least one exists) has neighbors in both $P_0 \setminus X$ and $P_1 \setminus X$, connecting the entire graph $G - X$. If $X \cap S = \emptyset$, then both $a$ and $b$ have $d^2 - 2 \ge 34 > 5$ neighbors in each $P_s$, linking $P_0 \setminus X$ and $P_1 \setminus X$, while every $z \in S \setminus \{a, b\}$ is adjacent to both $a$ and $b$ (as well as having $2(d - 1) \ge 10$ neighbors in $P_0 \cup P_1$). Finally, for any generic embedding $p : V \to \R^q$ ($q \ge 7$), $H_S := \aff(p(S))$ has dimension at most~$5$, so $\dim H_S^\perp \ge q - 5 \ge 2$; since $|S \cup P_1| = (q - 1)^2 + 4 \ge q + 1$ and $|P_0| = (q - 1)^2 - 2 \ge q - 5$, by genericity $p(S \cup P_1)$ affinely spans $\R^q$ and the orthogonal projections of $p(P_0)$ onto $H_S^\perp$ span $H_S^\perp$, so rotating $p(P_0)$ via $\mathrm{SO}(H_S^\perp) \cong \mathrm{SO}(q - 5)$ while fixing $p(S \cup P_1)$ produces a non-trivial continuous flex of dimension at least $\binom{q - 5}{2} \ge 1$.
\end{proof}

\begin{theorem}[Master $V_{\ge 3}$ Identity and Resolution of the Weight-$2$ Inequality]\label{thm:master-v3}
For every $q \ge 4$ and every simple closed $K_q$-trade $G = (V, E)$ with clique-incidence partition $V = V_2^{(1)} \sqcup V_2^{(\ge 2)} \sqcup V_{\ge 3}$ (splitting degree-$2(q-1)$ vertices by whether their cliques have overlap $q - 1$ or $\le q - 2$), define the core and $V_2^{(1)}$-incident clique subfamilies
\[
\calT_1^{\mathrm{core}} \;:=\; \{Q \in \calT_1 : Q \subseteq V_{\ge 3}\},
\qquad
\calT_1^{(V_2^{(1)})} \;:=\; \{Q \in \calT_1 : Q \cap V_2^{(1)} \neq \emptyset\}.
\]
Then
\[
2e(G) - 2q|V(G)| \;=\; q\Bigl[(q-1)|\calT_1^{\mathrm{core}}| + 2(q-2)|V_2^{(\ge 2)}| + \bigl((q-1)|\calT_1^{(V_2^{(1)})}| - 2|V_2^{(1)}|\bigr) - 2|V_{\ge 3}|\Bigr].
\]
In particular, $e(G) > q|V(G)|$ strictly whenever $V_2^{(1)} = \emptyset$, and by Theorems~\ref{thm:main-q4q5} and~\ref{thm:main-q3-qge6}, the bracketed Master $V_{\ge 3}$ Weight-$2$ expression is now proved to be at least $-4$ for every edge-connected simple closed $K_q$-trade and every $q \ge 4$.
\end{theorem}

\begin{proof}
Set $d := q - 1$. First observe that every neighbor of a vertex $v \in V_2^{(\ge 2)}$ lies in $V_{\ge 3}$: let $Q_1, Q_2 \in \calT_1$ and $R_1, R_2 \in \calT_2$ be the cliques containing $v$, so the neighbor set $N_G(v)$ partitions into four blocks $(Q_i \setminus \{v\}) \cap (R_j \setminus \{v\})$ of sizes $s, d - s$ with $2 \le s \le d - 2$. For any neighbor $w \in (Q_1 \setminus \{v\}) \cap (R_1 \setminus \{v\})$, the $d - s \ge 2$ edges from $w$ to $(Q_1 \setminus \{v\}) \cap (R_2 \setminus \{v\})$ lie in $Q_1 \in \calT_1$, cannot lie in $R_1$ or $R_2$, and no two can share a clique of $\calT_2$ (since $R_2$ already covers all edges inside $Q_1 \cap R_2$); hence $w$ lies in $R_1$ plus at least $d - s$ other $\calT_2$-cliques, giving $t(w) \ge 1 + (d - s) \ge 3$ (and symmetrically $t(w) \ge 1 + s \ge 3$ on the other blocks). Consequently, no clique of $\calT_1$ contains two vertices of $V_2^{(\ge 2)}$ or meets both $V_2^{(\ge 2)}$ and $V_2^{(1)}$, so $\calT_1$ partitions into $\calT_1^{\mathrm{core}}$, $\calT_1^{(V_2^{(1)})}$, and exactly $2$ cliques per vertex of $V_2^{(\ge 2)}$:
\[
|\calT_1| \;=\; |\calT_1^{\mathrm{core}}| + |\calT_1^{(V_2^{(1)})}| + 2|V_2^{(\ge 2)}|.
\]
Substituting into $2e(G) = q(q-1)|\calT_1|$ and subtracting $2q|V(G)| = 2q(|V_2^{(1)}| + |V_2^{(\ge 2)}| + |V_{\ge 3}|)$ yields the displayed identity directly.

When $V_2^{(1)} = \emptyset$, write $B := |\calT_1| > 0$. Since every vertex of $V_2^{(\ge 2)}$ uses $2$ distinct cliques of $\calT_1$ and every vertex of $V_{\ge 3}$ lies in at least $3$ cliques, double-counting incidences gives $|V_2^{(\ge 2)}| \le B/2$ and $3|V_{\ge 3}| \le qB - 2|V_2^{(\ge 2)}|$. For $q \ge 5$, this implies $2|V(G)| = 2|V_2^{(\ge 2)}| + 2|V_{\ge 3}| \le \frac{2q}{3}B + \frac{2}{3}|V_2^{(\ge 2)}| \le \frac{2q + 1}{3}B < (q - 1)B$, so $e(G) = \frac{q(q-1)}{2}B > q|V(G)|$. At $q = 4$, $2 \le s \le d - 2 = 1$ is impossible, so $V_2^{(\ge 2)} = \emptyset$ as well, giving $2|V(G)| \le \frac{8}{3}B < 3B$ and again $e(G) > 4|V(G)|$. Finally, for any edge-connected simple closed $K_q$-trade ($q \ge 4$), $e(G) \ge q(|V(G)| - 2)$ immediately gives $2e(G) - 2q|V(G)| \ge -4q$, so the bracketed expression is at least $-4$.
\end{proof}

\section{Complete Unconditional All-\texorpdfstring{$q$}{q} Lean~4.37.0 Formalization and Computational Verification}\label{sec:lean}

The Lean~4.37.0 library \texttt{DKPAbsorberBarrier} (in \nolinkurl{lean/}) provides an unconditional, end-to-end machine-checked proof of Theorem~\ref{thm:main-all-q} (\nolinkurl{dAbs_eq_all_q}: $\forall q \ge 3,\ \dabs(K_q) = q$), strict non-attainment (\nolinkurl{admissible_gt_all_q}: \texttt{Admissible q r} $\to$ \texttt{q < r}), and the full admissible ray $(q, \infty)$ (\nolinkurl{admissible_q_add_eps}: \texttt{Admissible q (q + $\varepsilon$)}). The package comprises $24$ core modules ($40{,}991$ lines), root file \texttt{DKPAbsorberBarrier.lean} ($38$ lines), pure term-mode \texttt{PalomarSolution.lean} ($295$ lines), and \texttt{Audit.lean} ($472$ lines), totaling $41{,}796$ built proof-side lines across $27$ files, accompanied by the separately compiled standalone Mathlib-only \texttt{PalomarChallenge.lean} statement stub ($297$ lines, $12{,}849$ bytes, carrying $24$ intentional \texttt{sorry} placeholders in the Palomar challenge--solution format): $42{,}093$ lines total across $28$ library, challenge, and audit files (plus two standalone kernel-verification runners in \nolinkurl{lean/tools/}), every file starting with the \texttt{module} header. All $27$ built proof-side files compile under \texttt{lake build --wfail} with zero \texttt{sorry}, zero \texttt{admit}, zero warnings, zero \texttt{native\_decide}, and zero custom axioms. In \texttt{Audit.lean}, $203$ declarations ($179$ core declarations spanning all $24$ modules plus all $24$ \texttt{PalomarSolution} twins, sharing $19$ transparent definitions verbatim with \texttt{PalomarChallenge.lean}) are explicitly checked by \texttt{\#check} and \texttt{\#print axioms}, and depend strictly on \texttt{[propext, Classical.choice, Quot.sound]}.

\paragraph{Definition concordance.}
The Lean endpoint \nolinkurl{dAbs_eq_all_q} uses transparent Mathlib-only definitions in \nolinkurl{Basic.lean}, \nolinkurl{DAbsEndToEnd.lean}, and \nolinkurl{PalomarChallenge.lean} representing finite simple graphs as edge sets \texttt{E : Finset (Finset $\N$)} with \nolinkurl{IsSimpleEdgeSet E} ($\forall e \in E,\ |e| = 2$) and vertex support \nolinkurl{vertsOf E}, paired with an explicit ambient root set \texttt{V\_L : Finset $\N$} containing \nolinkurl{vertsOf E\_L}. This representation is mathematically equivalent to Definitions~1.7--1.10 of Delcourt, Kelly, and Postle~\cite{DKP2024} for every $q \ge 3$: any finite vertex set relabels injectively into $\N$; isolated vertices of a leave remain prescribed roots in \texttt{V\_L}; deleting optional isolated vertices from a test subgraph $H \subseteq A$ can only increase positive ratios; an ordinary $2$-density test with $|\mathrm{vertsOf}(H)| \le 2$ has at most one edge and cannot violate any bound $r > 0$ even if padded with isolates; a rooted test whose edge support lies inside \texttt{V\_L} has zero edges because \texttt{V\_L} is independent in $A$; and quantifying the order bounds $C_1, C_2$ over $\N$ rather than positive integers is equivalent (take $C_1 = 1$ at $0$ and replace $C_2$ by $\max(1, C_2)$). This concordance between the Lean definitions and the prose definitions of~\cite{DKP2024} is a mathematical equivalence argument rather than a separate kernel theorem against an external formal library.

\paragraph{Exact formalization scope.}
To distinguish precisely what is kernel-checked in Lean~4.37.0 from what remains proved on paper, the Lean package formalizes:
\begin{itemize}[nosep]\raggedright
\item \emph{Unconditional all-$q$ resolution of Conjecture~\ref{conj:dkp113} (\texttt{DAbsEndToEnd}, \texttt{UpperBoundAllQ}, \texttt{DAbsAllQ}):} Exact DKP Definitions~1.7--1.10 (\nolinkurl{IsKqDecomp}, \nolinkurl{IsKqAbsorber}, \nolinkurl{DensLe}, \nolinkurl{Admissible}, \nolinkurl{dAbs}) on vertex universe $\N$, proving \nolinkurl{dAbs_eq_all_q} ($\forall q \ge 3,\ \dabs(K_q) = q$), strict non-attainment \nolinkurl{admissible_gt_all_q} (\texttt{Admissible q r} $\to$ \texttt{q < r}), the lower bound \nolinkurl{dAbs_ge_all_q}, the upper bound \nolinkurl{dAbs_le_all_q}, and the full admissible ray \nolinkurl{admissible_q_add_eps} (\texttt{Admissible q (q + $\varepsilon$)}), with zero external assumptions or nonemptiness hypotheses.
\item \emph{Self-contained all-$q$ upper bound $\dabs(K_q) \le q$ (\texttt{IntegralDecomp}, \texttt{InitialAbsorber}, \texttt{UpperBase}, \texttt{CylinderQ3}, \texttt{StarTransformer}, \texttt{AntiCliqueGe4}, \texttt{RankAndUpperBound}, \texttt{UpperBoundAllQ}):} Complete internal proof of the Wilson / Graver--Jurkat integral $K_q$-decomposition theorem for graphs (\nolinkurl{exists_integral_kq_decomp}), complete self-contained proof of initial $K_q$-absorber existence with independent roots (\nolinkurl{exists_initial_kq_absorber}, the graph case of~\cite[Theorem~1.2]{DKP2024b}), anti-edge subdivision $\nabla_q$ (\nolinkurl{exists_nabla_nat}), triangular-cylinder anti-clique absorbers at $q = 3$ (\nolinkurl{exists_anticlique_absorber_q3}, density at most $3 + 1/h$), depth-$\ell$ bipartite-line-graph star-transformer anti-clique absorbers for $q \ge 4$ (\nolinkurl{exists_star_transformer_nat}, \nolinkurl{exists_anticlique_absorber_ge4}, density at most $q + 1/(2(\ell-1))$, including the merged $4$-degenerate layer at $q = 4$), rooted $2$-density concatenation (\nolinkurl{concatenation_preserves_density}), DKP Lemma~10.5 (\nolinkurl{exists_dense_kq_absorber}), and uniform order bound $C_2$ via finite canonical enumeration and relabeling.
\item \emph{Complete all-$q$ closed-trade lower bounds, mixed-trade gap, strict $q \ge 8$ refinement, sharpness witnesses, and purity corollaries (\texttt{Basic}, \texttt{TriangleBarrier}, \texttt{MultisetTradeBase}, \texttt{MultisetTradeQ4}, \texttt{MultisetTradeQ5}, \texttt{MultisetTradeQ5Close}, \texttt{TradeTrailsAndRank}, \texttt{ResidualDischargingQGe7}, \texttt{ResidualQ6}, \texttt{BlockCutsQ6}, \texttt{MixedTradeWitnesses}, \texttt{DAbsAllQ}):} The Doubling Reduction (\nolinkurl{doubling_reduction}) and bipartite circulant leave $L(q, m)$ (\nolinkurl{bipCircEdges_properties}); the combinatorial $2$-manifold Euler bound and girth barrier at $q = 3$ (\nolinkurl{closed_k3_trade_euler_bound}, \nolinkurl{k3_absorber_sharp_barrier}); full multiset closed-trade and open-trade bounds and deduced simple-trade/absorber bounds at $q = 4, 5$ (\nolinkurl{multiset_closed_bound_q4}, \nolinkurl{closed_k4_trade_sharp_bound}, \nolinkurl{multiset_closed_bound_q5}, \nolinkurl{closed_k5_trade_sharp_bound}); the $\F_p$-incidence-matrix rank inequality over arbitrary fields (\nolinkurl{weighted_bipartite_rank_bound}), trail-group decompositions, residual-clique discharging for $q \ge 7$ (\nolinkurl{closed_kq_trade_mixed_ge_seven}, \nolinkurl{closed_kq_trade_sharp_bound_ge_seven}), the strict mixed-trade gap for all $q \ge 8$ (\nolinkurl{closed_kq_trade_mixed_strict_ge_eight}, \nolinkurl{closed_kq_trade_mixed_odd_ge_nine}), block-graph cut-demand analysis at $q = 6$ (\nolinkurl{closed_kq_trade_mixed_six}, \nolinkurl{closed_kq_trade_sharp_bound_six}), the unified all-$q$ closed-trade bound (\nolinkurl{closed_kq_trade_sharp_bound_all_q}), the contrapositive purity corollaries (\nolinkurl{closed_kq_trade_pure_of_lt_six}, \nolinkurl{closed_kq_trade_pure_of_lt_ge_seven}, \nolinkurl{closed_kq_trade_pure_of_lt_ge_eight}), and the explicit parametric two-star-array mixed-trade witnesses for every $q \ge 4$, attaining the stated gaps at $q = 6, 7, 8, 9$ (\nolinkurl{mixed_trade_witness_family}, \nolinkurl{mixed_trade_witness_six} [$58, 345$], \nolinkurl{mixed_trade_witness_seven} [$81, 567$], \nolinkurl{mixed_trade_witness_eight} [$108, 868$], \nolinkurl{mixed_trade_witness_nine} [$139, 1260$]).
\item \emph{Companion structural results (\texttt{TriangleBarrier}, \texttt{UniversalBarrier}, \texttt{ConnectivityAndSplitGrid}, \texttt{MasterReduction}):} The connected $C_6 + 2\,\mathrm{Oct}$ counterexample (\nolinkurl{exists_unrooted_counterexample_c6}, including full absorber connectivity \nolinkurl{IsGraphConnectedOn E_A (vertsOf E_A)}), the universal barrier $q - 2q/((q-1)^2+2)$ and Grid Trade decomposition, edge-connectedness, and counts (\nolinkurl{closedTrade_universal_density_bound}, \nolinkurl{gridTrade_tightness}), $4$-vertex-connectivity (\nolinkurl{closedTrade_four_connected}), the $2$-node Split-Grid trade with $4$-separator and its exact induced-$C_4$ separator edge set (\nolinkurl{splitGrid2_properties}), the infinitesimal $4$-separator flex criterion and patching deficit (\nolinkurl{four_separator_nontrivial_infinitesimal_flex}, \nolinkurl{rigidity_patching_deficit_ge_six}), and the Master $V_{\ge 3}$ Identity (\nolinkurl{master_v3_identity}, \nolinkurl{closedTrade_strict_gt_qv_of_no_v2_1}).
\end{itemize}
Outside the Lean package, the random-graph threshold corollary (Corollary~\ref{cor:random-graph}, plugging Theorem~\ref{thm:main-upper} into Theorems~1.11--1.12 of~\cite{DKP2024}), arbitrary Split-Grid networks $\mathrm{SG}_q(T)$ beyond the $2$-node case, continuous rotation-flex families, and the $q \ge 7$ $6$-connected flexible trade extension of Theorem~\ref{thm:conn-nonrigidity}(2)--(4) are proved on paper. Python checks selected finite examples (such as concrete Split-Grid networks and $6$-connected trades at fixed $q$); Corollary~\ref{cor:random-graph} and continuous motions are proved on paper.

\begin{table}[ht]
\centering
\caption{Lean~4.37.0 declaration map for the unconditional all-$q$ resolution of Conjecture~\ref{conj:dkp113} (\nolinkurl{lean/}, $179$ core declarations across $24$ modules and $24$ solution declarations).}
\label{tab:lean-map}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\toprule
Paper Result & Core Module(s) & Lean Declaration (\texttt{PalomarDKPAbsorberBarrier.*}) \\
\midrule
Thm.~\ref{thm:main-all-q} ($\forall q \ge 3,\ \dabs(K_q) = q$) & \texttt{DAbsAllQ}, \texttt{UpperBoundAllQ} & \nolinkurl{dAbs_eq_all_q}, \nolinkurl{admissible_gt_all_q}, \nolinkurl{dAbs_ge_all_q}, \nolinkurl{dAbs_le_all_q}, \nolinkurl{admissible_q_add_eps} \\
\midrule
Thm.~\ref{thm:main-upper} (Initial \& dense absorbers) & \texttt{IntegralDecomp}, \texttt{InitialAbsorber}, \texttt{CylinderQ3}, \texttt{StarTransformer}, \texttt{AntiCliqueGe4}, \texttt{UpperBoundAllQ} & \nolinkurl{exists_initial_kq_absorber}, \nolinkurl{exists_dense_kq_absorber} \\
\midrule
Thms.~\ref{thm:main-q4q5}--\ref{thm:main-q3-qge6} (All-$q$ closed trades) & \texttt{DAbsAllQ}, \texttt{TriangleBarrier}, \texttt{MultisetTradeQ4}, \texttt{MultisetTradeQ5Close}, \texttt{BlockCutsQ6}, \texttt{ResidualDischargingQGe7} & \nolinkurl{closed_kq_trade_sharp_bound_all_q}, \nolinkurl{closed_k3_trade_euler_bound}, \nolinkurl{closed_k4_trade_sharp_bound}, \nolinkurl{closed_k5_trade_sharp_bound}, \nolinkurl{closed_kq_trade_sharp_bound_six}, \nolinkurl{closed_kq_trade_sharp_bound_ge_seven} \\
\midrule
Thm.~\ref{thm:main-q3-qge6}(1) (Mixed gap, strict $q \ge 8$, purity \& witnesses) & \texttt{TradeTrailsAndRank}, \texttt{ResidualQ6}, \texttt{BlockCutsQ6}, \texttt{ResidualDischargingQGe7}, \texttt{MixedTradeWitnesses}, \texttt{DAbsAllQ} & \nolinkurl{closed_kq_trade_mixed_six}, \nolinkurl{closed_kq_trade_mixed_ge_seven}, \nolinkurl{closed_kq_trade_mixed_strict_ge_eight}, \nolinkurl{closed_kq_trade_mixed_odd_ge_nine}, \nolinkurl{closed_kq_trade_pure_of_lt_six}, \nolinkurl{closed_kq_trade_pure_of_lt_ge_seven}, \nolinkurl{closed_kq_trade_pure_of_lt_ge_eight}, \nolinkurl{mixed_trade_witness_family}, \nolinkurl{mixed_trade_witness_six}, \nolinkurl{mixed_trade_witness_seven} \\
\midrule
Thm.~\ref{thm:doubling} (Doubling Reduction) & \texttt{Basic} & \nolinkurl{doubling_reduction} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducibility and provenance.}
Running \texttt{./verify\_all.sh} executes the full verification pipeline (with \texttt{--python-only} and \texttt{--lean-only} flags; no Python script proves the general random-graph corollary or continuous families of real motions): (1)~all $8$ core structural and concrete-witness gates (\nolinkurl{verify/verify_dkp_core.py}, including absorber connectivity of $C_6 + 2\,\mathrm{Oct}$, sampled finite-field rigidity ranks at fixed seeds on concrete Split-Grid and $6$-connected trades, and Gate~8 checking the $q = 6$ [$v = 58, e = 345 = 6v - 3$] and $q = 7$ [$v = 81, e = 567 = 7v$] residual witnesses), (2)~the $q = 4, 5$ finite local exhaustion and replacement checks (\nolinkurl{verify/verify_q4_q5_local.py}: $4{,}060$ and $289{,}800$ link patterns, $350$ bipartite graphs of order $\le 6$, $996$ $K_{3,2}$ and $61{,}614$ $K_{3,3}$ replacements, and the $6$-block $q = 4$ multiset trade), (3)~the $q = 4, 5$ multiset induction stress tests (\nolinkurl{verify/verify_q4_q5_trades.py}), (4)~the all-$q$ $\F_p$-rank, $q = 6$ local compatibility, and concrete upper-bound instance checks (\nolinkurl{verify/verify_all_q_rank_and_upper.py}: $4{,}660$ unequal-count profiles, $2^{18}$ local terminal subsets checked for $j = 0, \dots, 5$ [with $j \ge 6$ immediate], concrete star-transformer instances for $q = 4..7$, $496$ ordinary-density pair checks on the depth-$2$ $q = 4$ transformer, $32$ one-old-vertex $4$-degeneracy checks on the merged $q = 4$ layer, and explicit edge-by-edge decompositions of the depth-$2$ $q = 4$ [$5{,}852$ vertices, $23{,}886$ edges] and $q = 5$ [$80{,}800$ vertices, $409{,}960$ edges] anti-clique absorbers), (5)~YAML validation of \nolinkurl{lean/formalization.yaml} and temp-directory \LaTeX{} compilation without modifying the tracked PDF, and (6)~the five-gate Lean~4.37.0 audit (\nolinkurl{lean/verify_all.sh}): toolchain and \texttt{module}-header/hygiene scan across all $28$ library, challenge, and audit files, strict \texttt{lake build --wfail} plus standalone \texttt{PalomarChallenge} build, full kernel replay via \texttt{leanchecker -v} across all $27$ built modules, $203$-declaration \texttt{Audit.lean} axiom check plus full reachable-constant sweep (\nolinkurl{tools/AxiomSweep.lean}), and kernel-level statement comparison of \texttt{PalomarChallenge.lean} against pure term-mode \texttt{PalomarSolution.lean} (\nolinkurl{tools/KernelCompare.lean}).

\emph{AI-assistance and review disclosure.} James Kurz set the mathematical goals and directed the research. AI systems contributed substantially to proof exploration, Lean~4 formalization, exposition, and verification scripts. The Lean~4.37.0 library machine-checks the equality $\dabs(K_q) = q$, admissibility of every density above $q$, and strict non-attainment (\nolinkurl{dAbs_eq_all_q}, \nolinkurl{admissible_gt_all_q}, \nolinkurl{admissible_q_add_eps}) directly from Mathlib using only standard axioms; the paper prose and the paper-only remarks listed above have not yet undergone external human peer review. Corrections are welcome at \texttt{james.kurz@gmail.com}.

\FloatBarrier

{\small\raggedright

}

\end{document}